\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{booktabs,microtype,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\mathtoolsset{showonlyrefs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newtheorem{definition}[lemma]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\trdeg}{\operatorname{trdeg}}

\DeclareMathOperator{\spanF}{span}

\def\calB{\mathcal{B}}
\def\calC{\mathcal{C}}
\def\calD{\mathcal{D}}
\def\calE{\mathcal{E}}

\def\calK{\mathcal{K}}

\def\calM{\mathcal{M}}

\def\calO{\mathcal{O}}

\def\calT{\mathcal{T}}

\def\bbA{\mathbb{A}}

\def\bbC{\mathbb{C}}

\def\bbF{\mathbb{F}}

\def\bbQ{\mathbb{Q}}

\newcommand{\Zcl}{\operatorname{Zcl}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\wt}{\operatorname{wt}}

\title{Ax-Schanuel for Carlitz Exponentials of Several Ranks}
\author{Aleksandar Todorov\\
\small Faculty of Science and Engineering, University of Groningen\\
\small Broerstraat 5, Groningen, 9712 CP, the Netherlands\\
\small \href{mailto:atodorov.rs@gmail.com}{atodorov.rs@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $q$ be a prime power, let $\bbF_q$ be the finite field with $q$ elements, and let $k=\bbF_q(\theta)$ be the rational function field in an indeterminate $\theta$. We prove an analogue of Ax's theorem on Schanuel's conjecture for the Carlitz exponential $e_C$. More precisely, if $x_1,\ldots,x_n$ are power series without constant term over an algebraically closed field $C$ containing $k$ that are linearly independent over $k$, then the transcendence degree of $C(x_1,\ldots,x_n,e_C(x_1),\ldots,e_C(x_n))$ over $C$ is at least $n$ plus the dimension of the formal germ they parametrize. More generally, we prove a sharp bound of the same kind that treats at once the Carlitz exponentials of the fields $\bbF_{q^r}(\theta)$ for several integers $r\geq1$, together with their hyperderivatives with respect to $\theta$ of arbitrary order. Since differentiation gives no information about the Carlitz exponential, the proof combines a positive characteristic form of Ax's argument with an arithmetic study of the reciprocal Carlitz factorials at primes of large degree. As applications, we describe the intersections of algebraic varieties with the graphs of these exponentials and prove an Ax-Lindemann theorem. The main theorems have been fully formalized in the Lean~4 proof assistant.
\end{abstract}


\section{Introduction}\label{sec:introduction}
In 1971, Ax proved a functional version of Schanuel's conjecture \cite{ax_on_schanuels}. His theorem bounds from below the transcendence degree of a family of power series together with their exponentials, and thereby limits the algebraic relations that can persist along a family. In its simplest form, it states that if $f_1,\ldots,f_n\in t\bbC[[t]]$ are power series without constant term that are linearly independent over $\bbQ$, then
\begin{equation*}
    \trdeg_\bbC\bbC\bigl(f_1,\ldots,f_n,\exp(f_1),\ldots,\exp(f_n)\bigr)\geq n+1,
\end{equation*}
where $\trdeg_F E$ denotes the transcendence degree of a field extension $E/F$. For power series in several variables $t_1,\ldots,t_m$, the number $1$ is replaced by the rank of the Jacobian matrix $(\partial f_i/\partial t_j)$, which is the dimension of the family of points $(f_1,\ldots,f_n)$. In other words, power series and their exponentials satisfy no more algebraic relations than those forced by linear relations among the power series themselves.

Ax's theorem is the functional counterpart of Schanuel's conjecture \cite{lang1966}, which predicts that for all complex numbers $z_1,\ldots,z_n$ that are linearly independent over $\bbQ$, the field $\bbQ(z_1,\ldots,z_n,\exp(z_1),\ldots,\exp(z_n))$ has transcendence degree at least $n$ over $\bbQ$. Functional statements such as Ax's theorem, now called Ax-Schanuel theorems, also have a geometric meaning. They say that an algebraic variety can meet the graph of the exponential map in a set of unexpectedly large dimension only for a structural reason, namely along translates of rational linear subspaces. This makes them a key ingredient in the study of unlikely intersections, which asks when an algebraic variety meets a countable union of special subvarieties more often than a dimension count predicts \cite{pilazannier2008,pila2022}. Ax-Schanuel theorems have since been established for many transcendental functions in characteristic zero, notably for the modular $j$-function by Pila and Tsimerman \cite{pilatsimerman2016} and for Shimura varieties by Mok, Pila and Tsimerman \cite{mokpilatsimerman2019}.

There is an analogous theory over function fields of positive characteristic, in which the classical exponential function is replaced by the Carlitz exponential \cite{carlitz1935,goss1996}. Let $q$ be a power of a prime $p$, let $\bbF_q$ be the finite field with $q$ elements, and let $A=\bbF_q[\theta]$ and $k=\bbF_q(\theta)$ be the polynomial ring and rational function field in an indeterminate $\theta$, respectively. We denote by $k_\infty=\bbF_q((\theta^{-1}))$ the completion of $k$ at the infinite place, by $\bbC_\infty$ the completion of an algebraic closure of $k_\infty$, and by $\overline{k}$ the algebraic closure of $k$ inside $\bbC_\infty$. The Carlitz exponential is defined by
\begin{equation*}
    e_C(z)=\sum_{h=0}^{\infty}\frac{z^{q^h}}{D_h},
\end{equation*}
where the Carlitz factorials $D_h\in A$ are given by $D_0=1$ and
\begin{equation*}
    D_h=\prod_{j=0}^{h-1}\bigl(\theta^{q^h}-\theta^{q^j}\bigr),\qquad h\geq1.
\end{equation*}
It defines an entire, $\bbF_q$-linear and surjective function on $\bbC_\infty$ whose kernel is $A\widetilde{\pi}$ for a Carlitz period $\widetilde{\pi}$. The elements $e_C(1)$ and $\widetilde{\pi}$ are the respective function field analogues of $e$ and $2\pi i$. Instead of $\exp(z+w)=\exp(z)\exp(w)$, the Carlitz exponential satisfies
\begin{equation*}
    e_C(z+w)=e_C(z)+e_C(w)
    \qquad\text{and}\qquad
    e_C(\theta z)=\theta e_C(z)+e_C(z)^q.
\end{equation*}
The second identity says that multiplication by $\theta$ on the source corresponds to the polynomial $\theta X+X^q$ on the target. This defines an action of $A$ on the additive group, called the Carlitz module. More generally, a Drinfeld module of rank $r$ over $A$ is an action of $A$ on the additive group in which $\theta$ acts by an $\bbF_q$-linear polynomial $\theta X+a_1X^q+\cdots+a_rX^{q^r}$ with $a_r\neq0$, and each Drinfeld module has an exponential function with the analogous properties \cite{goss1996,papikian2023}. The Carlitz module has rank one, and Drinfeld modules of rank two are the analogues of elliptic curves. In 1995, Denis proposed a positive characteristic analogue of Schanuel's conjecture for the Carlitz exponential \cite{denis1995}, \cite[Conjecture~2.1]{pellarin2017}, and its algebraic cases are the subject of a rich theory \cite{thiery1995,papanikolas2008,todorov2026factorial}.

It is natural to ask whether Ax's theorem also has an analogue for the Carlitz exponential. Since the coefficients of $e_C$ lie in $k$, the series $e_C(x)$ makes sense for every power series $x$ without constant term over a field containing $k$. This leads to the following motivating problem.
\begin{equation}\label{eq:motivating-problem}
    \begin{gathered}
        \text{Let $C$ be an algebraically closed field containing $k$. If $x_1,\ldots,x_n\in tC[[t]]$}\\
        \text{are linearly independent over $k$, is }
        \trdeg_C C\bigl(x_1,\ldots,x_n,e_C(x_1),\ldots,e_C(x_n)\bigr)\geq n+1?
    \end{gathered}
\end{equation}

Ax's proof does not carry over to this setting. It relies on differentiation, and the derivative of the Carlitz exponential is $e_C'(z)=1$, so it carries no information about the function. More generally, every derivation annihilates all $p$-th powers, even those that are not constant. Kowalski developed positive characteristic versions of Ax's theorem and proved Ax-Schanuel theorems for additive power series with constant coefficients \cite{kowalski2012,kowalski2019}. As he points out, the Carlitz exponential lies outside this framework because its coefficients involve the transcendental element $\theta$ \cite[Section~3]{kowalski2024}. More recently, Binyamini, Novikov and Saettone proved an Ax-Lindemann theorem for products of two Drinfeld modules of equal rank \cite{bns2026pilazannier}. An Ax-Lindemann theorem is weaker than an Ax-Schanuel theorem: it describes only the algebraic varieties that the exponential maps into an algebraic variety. They also proved an Ax-Schanuel theorem for the Drinfeld $j$-function in odd characteristic \cite{bns2026j}. They describe an Ax-Schanuel theorem for the exponential of a Drinfeld module as the natural next step, and note that already for the Carlitz module it would provide a crucial input towards a conjecture of Brownawell and Masser on unlikely intersections of curves with subgroups in powers of the Carlitz module \cite[p.~6]{bns2026j}, \cite{brownawellmasser2022}.

In this paper, we answer the motivating problem \eqref{eq:motivating-problem} affirmatively for every prime power $q$. To this end, we develop a method in which differentiation is complemented by an arithmetic argument at the primes of $A$ of large degree. The method applies to the exponentials of several Drinfeld modules at once and to their derivatives with respect to $\theta$ of arbitrary order, so that the motivating problem becomes a special case of a more general statement.

\subsection{Main results}

We work with formal families, which play the role of the formal germ parametrized by $f_1,\ldots,f_n$ in Ax's theorem. Throughout, $C$ denotes an algebraically closed field containing $k$, and no topology on $C$ is needed. For an integer $n\geq1$ and a prime ideal $\mathfrak p$ of the ring of formal power series $C[[X_1,\ldots,X_n]]$, let
\begin{equation*}
    S=C[[X_1,\ldots,X_n]]/\mathfrak p
    \qquad\text{and}\qquad
    x_\nu=X_\nu\bmod\mathfrak p,\quad 1\leq\nu\leq n,
\end{equation*}
and let $L$ be the field of fractions of $S$. The series $e_C(X_\nu)$ lies in $C[[X_1,\ldots,X_n]]$, and we write $e_C(x_\nu)$ for its image in $S$. All transcendence degrees below are taken over $C$ inside $L$, and $\dim S$ denotes the Krull dimension of $S$. For example, if $x_1,\ldots,x_n\in tC[[t]]$ are power series as in \eqref{eq:motivating-problem}, we may take for $\mathfrak p$ the kernel of the substitution $X_\nu\mapsto x_\nu$, and then $\dim S=1$ as soon as one of the $x_\nu$ is nonzero.

\begin{theorem}\label{thm:carlitz}
If $x_1,\ldots,x_n$ are linearly independent over $k$, then
\begin{equation*}
    \trdeg_C C\bigl(x_1,\ldots,x_n,e_C(x_1),\ldots,e_C(x_n)\bigr)\geq n+\dim S.
\end{equation*}
\end{theorem}

In particular, Theorem~\ref{thm:carlitz} resolves the motivating problem \eqref{eq:motivating-problem}. The ring $S$ may be singular, and the result holds for every prime power $q$. For $n=1$ and $\mathfrak p=(0)$, it states that $X_1$ and $e_C(X_1)$ are algebraically independent over $C$. Every Drinfeld $A$-module of rank one over $C$ is isomorphic to the Carlitz module, so the same bound holds for all of their exponentials (Remark~\ref{rem:rank-one}).

Our main result treats several exponentials at once. For every integer $r\geq1$, let $A_r=\bbF_{q^r}[\theta]$ and $k_r=\bbF_{q^r}(\theta)$, and let $D_{r,h}$ be the Carlitz factorials for the field $\bbF_{q^r}$, namely $D_{r,0}=1$ and
\begin{equation*}
    D_{r,h}=\prod_{j=0}^{h-1}\bigl(\theta^{q^{rh}}-\theta^{q^{rj}}\bigr),\qquad h\geq1.
\end{equation*}
We consider the series
\begin{equation*}
    e_r(z)=\sum_{h=0}^{\infty}\frac{z^{q^{rh}}}{D_{r,h}},
\end{equation*}
so that $e_1=e_C$. The series $e_r$ is the Carlitz exponential of the larger constant field $\bbF_{q^r}$. It satisfies $e_r(\theta z)=\theta e_r(z)+e_r(z)^{q^r}$, so, viewed over $A$, it is the exponential of the Drinfeld module $\phi^{(r)}$ of rank $r$ in which $\theta$ acts by the polynomial $\theta X+X^{q^r}$. We write $\phi^{(r)}_a$ for the polynomial by which $a\in A_r$ acts, so that $e_r(az)=\phi^{(r)}_a(e_r(z))$. In the notation of the Frobenius $\tau(z)=z^q$, we have $\phi^{(r)}_\theta=\theta+\tau^r$.

We also allow derivatives with respect to $\theta$. For every integer $s\geq0$, let $\partial_\theta^{[s]}$ denote the Hasse hyperderivative of order $s$ with respect to $\theta$, characterized on monomials by $\partial_\theta^{[s]}(\theta^m)=\binom{m}{s}\theta^{m-s}$ \cite{jeong2011}. As in \cite{todorov2026factorial}, we define the coefficient hyperderivatives
\begin{equation*}
    e_r^{[s]}(z)=\sum_{h=0}^{\infty}\partial_\theta^{[s]}\Bigl(\frac{1}{D_{r,h}}\Bigr)z^{q^{rh}},
\end{equation*}
so that $e_r^{[0]}=e_r$, and differentiation is applied to the coefficients of the series. Since the roots of $y^{q^r}=y$ lie in $C$, we may view $k_r$ as a subfield of $L$.

\begin{theorem}\label{thm:main}
Let $r_1,\ldots,r_m$ be distinct positive integers and let $N_1,\ldots,N_m\geq0$ be integers. Let $\{1,\ldots,n\}=I_1\sqcup\cdots\sqcup I_m$ be a partition, and for every $1\leq i\leq m$ let $\rho_i$ be the dimension of the $k_{r_i}$-vector space spanned by the elements $x_\nu$ with $\nu\in I_i$. Then
\begin{equation*}
    \trdeg_C C\bigl(x_\nu,\ e_{r_i}^{[s]}(x_\nu)\ :\ 1\leq i\leq m,\ \nu\in I_i,\ 0\leq s\leq N_i\bigr)
    \geq\dim S+\sum_{i=1}^{m}(N_i+1)\rho_i.
\end{equation*}
\end{theorem}

Thus each block of arguments contributes $N_i+1$ to the transcendence degree for every dimension of its span, one for the exponential itself and one for each hyperderivative. Theorem~\ref{thm:carlitz} is the case of a single block with $r_1=1$ and $N_1=0$. Linear independence is measured inside each block, and the same element may occur in several blocks. For example, for finitely many pairs $(r,s)$, the series $e_r^{[s]}(T)$ are algebraically independent over $C(T)$ (Example~\ref{ex:one-variable}). Linear independence over $k_r$ rather than over $k$ is the right condition, since $e_r(\zeta z)=\zeta e_r(z)$ for every $\zeta\in\bbF_{q^r}$. An endomorphism of $\phi^{(r)}$ is an $\bbF_q$-linear polynomial that commutes with the action of $A$, and we show in Theorem~\ref{thm:endomorphisms} below that the endomorphisms are exactly the polynomials $\phi^{(r)}_a$ with $a\in A_r$. Finally, the bound is sharp: equality holds whenever the transcendence degree of the arguments equals $\dim S$, for instance when they parametrize a branch of an algebraic variety (Theorem~\ref{thm:closures}).

\subsection{Applications}

As a first application, we describe how an algebraic variety can meet the graphs of these exponentials. Let $M=\sum_i(N_i+1)|I_i|$, and consider the affine space $\bbA^{n+M}_C$ with coordinates $x_\nu$ for the arguments and $y_{\nu,s}$ for $\nu\in I_i$ and $0\leq s\leq N_i$ for the values. Let $T=(T_1,\ldots,T_n)$ be indeterminates, and write $\mathbf E(T)$ for the tuple of power series $e_{r_i}^{[s]}(T_\nu)$ in $C[[T]]$. For $(a,b)\in C^n\times C^M$, we call the formal germ $T\mapsto(a+T,\,b+\mathbf E(T))$ the translated graph $\Gamma_{a,b}$. Over $\bbC_\infty$, the graph of $\mathbf E$ near any of its points has this form, because the series are additive. We call a product $D=\prod_iD_i$ of linear subspaces $D_i\subseteq C^{I_i}$ defined over $k_{r_i}$ a rational direction, and we set $\wt(D)=\sum_i(N_i+1)\dim D_i$.

\begin{corollary}\label{cor:intersections}
Let $V\subseteq\bbA^{n+M}_C$ be an algebraic variety, let $U$ be an irreducible formal germ of $V\cap\Gamma_{a,b}$, and let $a+D$ be the smallest translate of a rational direction containing the projection of $U$ to the arguments. Then
\begin{equation*}
    \dim U+\wt(D)\leq\dim V.
\end{equation*}
The same holds over $\bbC_\infty$ for every irreducible rigid analytic subvariety $U$ of the intersection of $V$ with the graph of $\mathbf E$.
\end{corollary}

In particular, if $\dim V<\dim U+M$, then the arguments of $U$ satisfy a nontrivial linear relation over $k_{r_i}$ in one of the blocks. This is the analogue of the geometric form of Ax's theorem \cite{ax1972}, in the formulation discussed after \cite[Theorem~1.1]{pilatsimerman2016}.

Next, we determine the Zariski closures of the graphs over algebraic varieties. For a rational direction $D$, let $H_D\subseteq\bbA^{n+M}_C$ be the Zariski closure of the formal graph $t\mapsto(t,\mathbf E(t))$ over $D$. When all $N_i$ vanish, we write $H_D^{\mathrm{out}}$ for its projection to the values, and $\exp$ for the map $(z_\nu)\mapsto(e_{r_i}(z_\nu))$ on $\bbC_\infty^n$.

\begin{theorem}\label{thm:closures}
For every rational direction $D$, the variety $H_D$ is a connected algebraic subgroup of dimension $\dim D+\wt(D)$. Let $X\subseteq\bbA^n_C$ be an irreducible algebraic variety, let $a\in X$ be a smooth point, and let $a+D$ be the smallest translate of a rational direction containing $X$.
\begin{enumerate}
    \item[(a)] For every $b\in C^M$, the Zariski closure of the formal graph over $X$ at $(a,b)$ is $\{(x,y):x\in X,\ (x-a,y-b)\in H_D\}$, of dimension $\dim X+\wt(D)$.
    \item[(b)] Let $C=\bbC_\infty$ and $N_1=\cdots=N_m=0$. Then the Zariski closure of $\exp(X)$ is $\exp(a)+H_D^{\mathrm{out}}=\exp(a+D)$. In particular, if $X$ is maximal among the irreducible algebraic subvarieties of $\exp^{-1}(Y)$ for an algebraic variety $Y$, then $X=a+D$.
\end{enumerate}
\end{theorem}

Part (b) is an Ax-Lindemann theorem in arbitrary dimension for products of the modules $\phi^{(r)}$, of possibly different ranks. Call a connected algebraic subgroup of $\bbC_\infty^n$ that is stable under the action of $A$ on each coordinate a sub-$\phi$-module. As in \cite[Theorem~B]{bns2026pilazannier}, the images $\exp(a+D)$ are translates of sub-$\phi$-modules, and every such translate arises in this way (Lemma~\ref{lem:submodules}).

Theorem~\ref{thm:main} also determines the endomorphisms of the modules $\phi^{(r)}$, and shows that there are no morphisms between modules of different ranks.

\begin{theorem}\label{thm:endomorphisms}
Let $r,r'\geq1$.
\begin{enumerate}
    \item[(a)] Every endomorphism of $\phi^{(r)}$ over $C$ is of the form $\phi^{(r)}_a$ for a unique $a\in A_r$. In particular, $\End_C(\phi^{(r)})=A_r$.
    \item[(b)] If $r\neq r'$, then every morphism from $\phi^{(r)}$ to $\phi^{(r')}$ over $C$ is zero.
\end{enumerate}
\end{theorem}

Thus the condition in Theorem~\ref{thm:main} is linear independence over the field of fractions of the endomorphism ring, as in the theorem of Chang and Papanikolas on logarithms of Drinfeld modules \cite[Theorem~1.1.1]{changpapanikolas2012}. Part (b) explains why blocks of different ranks do not interact.

For other Drinfeld modules, the exponentials of modules of different ranks can be related. Binyamini, Novikov and Saettone give an example of two modules of ranks $q$ and $1$ whose exponentials $F_1$ and $F_2$ satisfy $F_2(x^q)=F_1(x)^q$ \cite[Example~3.5]{bns2026pilazannier}. Both of their modules are obtained from Carlitz modules by restriction of scalars along a purely inseparable extension. Our last result gives a lower bound for the transcendence degree of the values of the exponentials of all modules obtained in this way.

\begin{theorem}\label{thm:inseparable}
Let $t\in C$ be transcendental over $\bbF_q$ and let $P\in\bbF_q[T]$ be nonconstant with $P(t)=\theta$. For $1\leq\nu\leq n$, let $r_\nu\geq1$ and $e_\nu\geq0$ be integers, put $a_\nu=p^{e_\nu}$ and $t_\nu=t^{1/a_\nu}$, and let $\psi^{(\nu)}$ be the Drinfeld $A$-module obtained from the module $t_\nu X+X^{q^{r_\nu}}$ over $\bbF_q[t_\nu]$ by restriction of scalars along $\theta=P(t_\nu^{a_\nu})$. Let $F_\nu$ be the exponential of $\psi^{(\nu)}$. Then
\begin{equation*}
    \trdeg_C C\bigl(x_\nu,F_\nu(x_\nu):1\leq\nu\leq n\bigr)
    \geq\dim S+\sum_{r\geq1}\dim_{\bbF_{q^r}(t)}\spanF_{\bbF_{q^r}(t)}\{x_\nu^{a_\nu}:r_\nu=r\}.
\end{equation*}
\end{theorem}

The module $\psi^{(\nu)}$ has rank $r_\nu a_\nu\deg P$ over $A$, and its exponential satisfies $F_\nu(X)^{a_\nu}=e_{r_\nu,t}(X^{a_\nu})$, where $e_{r,t}$ denotes the series $e_r$ with $\theta$ replaced by $t$. The example of Binyamini, Novikov and Saettone is the case $P(T)=T$, $n=2$, $a_1=q$, $a_2=1$ and $r_1=r_2=1$. Theorem~\ref{thm:inseparable} shows that, for such modules, a drop in transcendence degree can only come from linear relations among the powers $x_\nu^{a_\nu}$, that is, from inverse images of linear relations under the power maps $x_\nu\mapsto x_\nu^{a_\nu}$. The bound is sharp when these powers parametrize a branch of an algebraic variety, by Lemma~\ref{lem:sharp}.

\medskip

Theorem~\ref{thm:main} can be seen as a functional analogue of a generalization of the strengthening of the Denis-Schanuel conjecture with coefficient derivatives \cite{denis1995}, \cite[Conjecture~2.2]{pellarin2017}, which concerns derivatives of order at most $p-1$. The weight $N_i+1$ matches the transcendence degrees obtained for exponential values at algebraic arguments \cite[Theorem~5]{todorov2026factorial}, for periods, logarithms and their hyperderivatives of Drinfeld modules \cite[Theorems~1.1.3 and~1.1.4]{namoijam2025}, and, under an openness assumption on the Galois representation, for Anderson modules \cite[Theorem~E]{maurischatnamoijam2026}. Theorem~\ref{thm:carlitz} was obtained independently and concurrently by Baker \cite[Theorem~3.1]{baker2026quasiminimality}, as an ingredient in a quasiminimality result for the Carlitz exponential, by an argument that also uses principal parts at primes of large degree. Several ranks and hyperderivatives are not treated there.

\medskip

The proofs combine a positive characteristic form of Ax's argument with arithmetic. Every additive power series can be written as a skew power series in the Frobenius $\tau$. In the spirit of Kowalski's work \cite{kowalski2019}, we first reduce Theorem~\ref{thm:main} to a rank condition for matrices over the division ring of skew Laurent series in $\tau$: whenever a matrix built from the exponentials drops rank, a linear relation over $k_{r_i}$ must hold inside one of the blocks. We then verify this condition arithmetically. Truncating the exponentials at a high power of $\tau$ produces an error with a pole coming from the reciprocal factorials $1/D_{r,h}$ at primes of $A$ of large degree. For several ranks and hyperderivatives, the contributions of the different blocks are separated by their local expansions at these primes and by a count of the primes at which they could cancel. Finally, a Chebotarev density estimate for function fields \cite{reichardt1936}, \cite[Proposition~6.4.8]{friedjarden2008} shows that there are too few such primes for a cancellation to occur.

\paragraph{Organization of the paper.}
Section~\ref{sec:prelim} collects the properties of additive series, the Carlitz factorials, the modules $\phi^{(r)}$, hyperderivatives and formal families. Section~\ref{sec:reduction} reduces Theorem~\ref{thm:main} to a rank condition for matrices of skew Laurent series. Section~\ref{sec:chebotarev} states the count of primes with prescribed Frobenius, and Section~\ref{sec:separation} uses it to separate the principal parts of the reciprocal factorials at primes of large degree. Theorems~\ref{thm:carlitz} and~\ref{thm:main} are proved in Section~\ref{sec:proof}, and the applications in Section~\ref{sec:consequences}. We discuss further directions in Section~\ref{sec:further} and describe the formal verification in Section~\ref{sec:formal}.

\paragraph{Formal verification.}
Theorems~\ref{thm:carlitz} and~\ref{thm:main} have been fully formalized in the Lean~4 proof assistant \cite{demoura2021lean4} using the Mathlib library \cite{mathlib2020}, including the count of primes used in the proof, and the proofs are checked by the Lean kernel. The formalizations of Theorems~\ref{thm:carlitz} and~\ref{thm:main} have been independently verified and registered in the Palomar registry \cite{palomar2026carlitzaxschanuel}. The formalization of the applications in Section~\ref{sec:consequences} is in progress. The formalization and the statements it proves are described in Section~\ref{sec:formal}.

\section{Preliminaries}\label{sec:prelim}

In this section we fix notation and collect the basic properties of the objects in the introduction. Throughout, $q=p^f$ is a power of a prime $p$, and $C$ is an algebraically closed field containing $k$. In particular $C$ is perfect, and $\theta\in C$ is transcendental over $\bbF_p$.

\subsection{Additive series and skew series}

A polynomial or power series $f(X)$ over $C$ is called additive if it is $\bbF_p$-linear, that is, if only the monomials $X^{p^j}$ occur in it. Such a series is determined by its coefficients, and we identify
\begin{equation*}
    f(X)=\sum_{j\geq0}c_jX^{p^j}
    \qquad\text{with}\qquad
    \sum_{j\geq0}c_j\mathrm{Fr}^j,
\end{equation*}
where $\mathrm{Fr}$ denotes the $p$-th power map. In particular, the $q$-th power map $\tau$ of the introduction is $\tau=\mathrm{Fr}^f$. Under this identification, composition of additive series corresponds to multiplication in the skew power series ring $C[[\mathrm{Fr}]]$, in which $\mathrm{Fr}\,c=c^p\,\mathrm{Fr}$ for $c\in C$. Additive polynomials form the subring $C[\mathrm{Fr}]$. Since $C$ is perfect, we may also invert $\mathrm{Fr}$, with $\mathrm{Fr}^{-1}c=c^{1/p}\,\mathrm{Fr}^{-1}$, and we denote by $\calD=C((\mathrm{Fr}))$ the ring of skew Laurent series with finitely many negative exponents. The order of a nonzero series is its smallest exponent, and the order of a matrix is the minimum of the orders of its entries.

Every nonzero element of $\calD$ is invertible: write it as $c\,\mathrm{Fr}^{a}(1+y)$ with $c\in C^\times$ and $y$ of positive order, and invert $1+y$ by the geometric series. Thus $\calD$ is a division ring, and matrices over $\calD$ have a well-defined rank, equal to the dimension of their left row space and of their right column space. The ring $C[\mathrm{Fr}]$ has a left and a right division algorithm, because $C$ is perfect, so it is a left and right Ore domain. Its division ring of fractions embeds into $\calD$, and Gaussian elimination shows that a matrix over $C[\mathrm{Fr}]$ has the same rank over this division ring and over $\calD$. Moreover, finitely many left fractions can be brought to a common left denominator.

A matrix $F$ over $C[[\mathrm{Fr}]]$ with $m$ rows and $n$ columns acts on columns of $n$ elements of the maximal ideal of a complete local $C$-algebra, by applying the corresponding additive series. The action of a product is the composition of the actions.

\subsection{Carlitz factorials and the modules \texorpdfstring{$\phi^{(r)}$}{phi(r)}}

Fix an integer $r\geq1$ and write $T_h=\theta^{q^{rh}}$ for $h\geq0$. By definition,
\begin{equation*}
    D_{r,h}=\prod_{j=0}^{h-1}(T_h-T_j),
\end{equation*}
so $D_{r,h}$ is the Carlitz factorial of the field $\bbF_{q^r}$. Since the factor $T_h-T_j$ is the $q^r$-th power of $T_{h-1}-T_{j-1}$ for $j\geq1$, we have
\begin{equation}\label{eq:factorial-recursion}
    D_{r,h}=(T_h-\theta)\,D_{r,h-1}^{q^r},\qquad h\geq1.
\end{equation}
In particular $D_{r,h}\in\bbF_p[\theta]$. Iterating the same computation gives, for all integers $h,a\geq0$,
\begin{equation}\label{eq:factorial-shift}
    D_{r,h+a}=D_{r,h}^{q^{ra}}\,K_a(T_{h+a}),
    \qquad
    K_a(Z)=\prod_{j=0}^{a-1}(Z-T_j).
\end{equation}

From \eqref{eq:factorial-recursion} we obtain the functional equation $e_r(\theta z)=\theta e_r(z)+e_r(z)^{q^r}$ of the introduction. It determines $e_r$, in the following sense.

\begin{lemma}\label{lem:uniqueness}
Let $f(z)=\sum_{j\geq0}f_jz^{q^j}$ be an $\bbF_q$-linear power series over $C$ such that $f(\theta z)=\theta f(z)+f(z)^{q^r}$. Then $f(z)=e_r(f_0z)$.
\end{lemma}

\begin{proof}
Comparing the coefficients of $z^{q^j}$ gives $(\theta^{q^j}-\theta)f_j=f_{j-r}^{q^r}$, where $f_{j-r}=0$ for $j<r$. Since $\theta$ is transcendental over $\bbF_p$, the factor $\theta^{q^j}-\theta$ is nonzero for $j\geq1$. Hence the coefficients are determined by $f_0$, and the series $e_r(f_0z)$ has the same linear coefficient and satisfies the same equation.
\end{proof}

For $a\in A_r$, let $\phi^{(r)}_a$ be the polynomial obtained by substituting the action of $\theta$, under composition, into $a$. Thus $\phi^{(r)}_\theta(X)=\theta X+X^{q^r}$, and $\phi^{(r)}_\zeta(X)=\zeta X$ for $\zeta\in\bbF_{q^r}$. Applying Lemma~\ref{lem:uniqueness} to $z\mapsto\phi^{(r)}_a(e_r(z))$ and to $z\mapsto e_r(az)$, which both satisfy the functional equation and have linear coefficient $a$, gives
\begin{equation}\label{eq:action}
    e_r(az)=\phi^{(r)}_a\bigl(e_r(z)\bigr),\qquad a\in A_r.
\end{equation}

\subsection{Hyperderivatives}

Let $w$ be an indeterminate. For $P\in\bbF_q[\theta]$ nonzero, the power series $P(\theta+w)\in k[[w]]$ has nonzero constant term $P(\theta)$ and is therefore invertible. Hence the substitution $\theta\mapsto\theta+w$ extends to a ring homomorphism
\begin{equation*}
    \calT\colon k\longrightarrow k[[w]],
    \qquad
    \calT(c)=\sum_{s\geq0}\partial_\theta^{[s]}(c)\,w^s,
\end{equation*}
which defines the hyperderivatives $\partial_\theta^{[s]}$ on $k$. Since $\calT$ is a ring homomorphism, the hyperderivatives satisfy the Leibniz rule $\partial_\theta^{[s]}(cd)=\sum_{i+j=s}\partial_\theta^{[i]}(c)\partial_\theta^{[j]}(d)$. Since $\calT(c^{p^a})=\calT(c)^{p^a}$ is a power series in $w^{p^a}$, we also have
\begin{equation}\label{eq:hasse-frobenius}
    \partial_\theta^{[s]}\bigl(c^{p^a}\bigr)=
    \begin{cases}
        \bigl(\partial_\theta^{[s/p^a]}c\bigr)^{p^a}, & p^a\mid s,\\
        0, & \text{otherwise.}
    \end{cases}
\end{equation}
The same construction applies to any field that is finitely generated and separable over $k$, and we use it in this generality in Section~\ref{sec:separation}.

Collecting the coefficient hyperderivatives into a single series, let
\begin{equation*}
    e_{r,w}(z)=\sum_{s\geq0}e_r^{[s]}(z)\,w^s=\sum_{h\geq0}\calT\bigl(D_{r,h}^{-1}\bigr)z^{q^{rh}}.
\end{equation*}
This is the series $e_r$ in which $\theta$ is replaced by $\theta+w$ in the coefficients. Applying $\calT$ to the coefficients of \eqref{eq:action} therefore gives, for $a\in A_r$,
\begin{equation}\label{eq:jet-action}
    e_{r,w}\bigl(a(\theta)z\bigr)+e_{r,w}\bigl((a(\theta+w)-a(\theta))z\bigr)=\phi^{(r),w}_a\bigl(e_{r,w}(z)\bigr),
\end{equation}
where $\phi^{(r),w}_a$ is the polynomial $\phi^{(r)}_a$ with $\theta$ replaced by $\theta+w$ in its coefficients. Since $a(\theta+w)-a(\theta)$ is divisible by $w$, the second term on the left is a polynomial in $z$ modulo $w^{N+1}$ for every $N$. Thus, modulo $w^{N+1}$, the values $e_r^{[s]}(az)$ for $0\leq s\leq N$ are given by polynomials in $z$ and in the values $e_r^{[s]}(z)$ for $0\leq s\leq N$. We use this in Section~\ref{sec:consequences}.

\subsection{Formal families}

Let $S=C[[X_1,\ldots,X_n]]/\mathfrak p$ be as in the introduction, with field of fractions $L$ and $h=\dim S$. We need the following properties of $L$.

\begin{lemma}\label{lem:formal-families}
\begin{enumerate}
    \item[(a)] $[L:L^p]=p^h$.
    \item[(b)] $\bigcap_{b\geq1}L^{p^b}=C$.
    \item[(c)] $L=L^p(x_1,\ldots,x_n)$. In particular, the differentials $dx_1,\ldots,dx_n$ span the $L$-vector space $\Omega_{L/C}$, which has dimension $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
The ring $S$ is a complete Noetherian local domain with residue field $C$. By the Cohen structure theorem \cite[\S29]{matsumura1986}, it is finite over a subring $S_0=C[[t_1,\ldots,t_h]]$ isomorphic to a ring of formal power series in $h$ variables. Let $L_0$ be the field of fractions of $S_0$, so that $L/L_0$ is finite.

(a) Since $C$ is perfect, $S_0$ is free over $S_0^p=C[[t_1^p,\ldots,t_h^p]]$ with basis the monomials $t^\beta$ with $0\leq\beta_i<p$. Hence $[L_0:L_0^p]=p^h$. For the finite extension $L/L_0$ we have $[L:L_0^p]=[L:L^p][L^p:L_0^p]=[L:L_0][L_0:L_0^p]$, and $[L^p:L_0^p]=[L:L_0]$ because the Frobenius is an isomorphism $L\to L^p$ mapping $L_0$ onto $L_0^p$. Thus $[L:L^p]=p^h$.

(b) First, $\bigcap_bL_0^{p^b}=C$: embedding $L_0$ into the field of iterated Laurent series in $t_1,\ldots,t_h$, an element of $L_0^{p^b}$ only involves exponents divisible by $p^b$ in each variable. Now let $a\in\bigcap_bL^{p^b}$. The fields $L_0(a^{1/p^b})\subseteq L$ increase with $b$ and lie in the finite extension $L$, so they stabilize from some $b_0$ on. For $j\geq0$, the minimal polynomial of $a^{1/p^{b_0+j}}$ over $L_0$ has the same degree as that of $a^{1/p^{b_0}}$, and raising its coefficients to the power $p^j$ gives a monic polynomial over $L_0^{p^j}$ vanishing at $a^{1/p^{b_0}}$. Hence the coefficients of the minimal polynomial of $a^{1/p^{b_0}}$ lie in $\bigcap_jL_0^{p^j}=C$. Since $C$ is algebraically closed, $a^{1/p^{b_0}}\in C$, and so $a\in C$.

(c) Since $C$ is perfect, $C[[X_1,\ldots,X_n]]$ is generated as a module over $C[[X_1^p,\ldots,X_n^p]]$ by the monomials $X^\beta$ with $0\leq\beta_\nu<p$. Hence every element of $S$ is a sum $\sum_\beta x^\beta s_\beta^p$ with $s_\beta\in S$, and $L=L^p(x_1,\ldots,x_n)$. For a field $L$ of characteristic $p$ with $[L:L^p]$ finite, the differentials of a set of generators of $L$ over $L^p$ span $\Omega_{L/C}=\Omega_{L/L^p}$, and its dimension is the exponent of $[L:L^p]$ \cite[\S26]{matsumura1986}.
\end{proof}

\section{Reduction to a rank condition}\label{sec:reduction}

In this section we reduce Theorem~\ref{thm:main} to a statement about matrices over the division ring $\calD=C((\mathrm{Fr}))$. The reduction works for an arbitrary matrix of additive series, and the arithmetic of the Carlitz factorials only enters in its verification in Section~\ref{sec:proof}.

\subsection{The rank condition}

Let $F$ be a matrix over $C[[\mathrm{Fr}]]$ with $m$ rows and $n$ columns, and let $\calB$ be a set of nonzero rows in $C^{1\times n}$. Think of the columns of $F$ as inputs and of its rows as outputs. A column $u=(u_1,\ldots,u_n)$ is called free if $cu=\sum_\nu c_\nu u_\nu\neq0$ for every $c\in\calB$.

\begin{definition}\label{def:rank-condition}
We say that $(F,\calB)$ satisfies the rank condition if the following holds. Let $P$ and $Q$ be matrices over $C[\mathrm{Fr}]$ with $s$ rows and with $n$ and $m$ columns, respectively, such that the block matrix $[P\ Q]$ has rank $s$ over $\calD$. If the matrix $P+QF$ has rank less than $s$ over $\calD$, then its row space over $\calD$ contains an element of $\calB$.
\end{definition}

To explain this condition, note that the rows of $[P\ Q]$ describe additive polynomial relations among inputs $u$ and outputs $Fu$: if $Pu+Q(Fu)=0$, then $(P+QF)u=0$. If the matrix $P+QF$ had full rank $s$, these relations would amount to $s$ independent additive relations among the inputs alone. A drop in rank means that the outputs satisfy relations not explained by relations among the inputs, and the rank condition asks that this only happens when the inputs satisfy a relation from $\calB$. For the exponentials of Theorem~\ref{thm:main}, $\calB$ consists of the rows supported in one block with entries in $k_{r_i}$.

\begin{proposition}\label{prop:criterion}
Assume that $(F,\calB)$ satisfies the rank condition. Let $S=C[[X_1,\ldots,X_n]]/\mathfrak p$ and $u=(x_1,\ldots,x_n)$ be as in the introduction, and assume that $u$ is free. Then
\begin{equation*}
    \trdeg_C C(u,Fu)\geq m+\dim S.
\end{equation*}
\end{proposition}

The proof occupies the rest of this section. Let $g=(u,Fu)$, viewed as a column of $n+m$ elements of the maximal ideal of $S$, let $\calK=C(g)\subseteq L$ be the field it generates, let $d=\trdeg_CK$ and $h=\dim S$. The idea is the following. Every row of formal power series in $\mathrm{Fr}$ that vanishes on $g$ produces a compatible sequence of elements of $\calK$ modulo high $p$-th powers. If $d$ were smaller than $m+h$, the differential calculation of Lemma~\ref{lem:differential} would produce a nonzero combination of the $m$ defining relations $Fu-Fu=0$ whose partial sums are high $p$-th powers in $\calK$ itself. Lemma~\ref{lem:finite-equations} turns such a combination into finitely many additive polynomial relations, and the rank condition then forces a relation from $\calB$ among the inputs.

\subsection{Finite additive equations}

\begin{lemma}\label{lem:finite-equations}
Let $A_*=\sum_{j\geq0}a_j\mathrm{Fr}^j$ be a row of length $n+m$ over $C[[\mathrm{Fr}]]$, with $a_j\in C^{1\times(n+m)}$. Suppose that
\begin{equation*}
    S_b=\sum_{j<b}a_j\,g^{p^j}\in \calK^{p^b}\qquad\text{for all }b\geq1,
\end{equation*}
where powers of columns are taken entrywise. Then $A_*$ is a left $\calD$-linear combination of finitely many rows $\rho$ over $C[\mathrm{Fr}]$ that satisfy $\rho g=0$.
\end{lemma}

\begin{proof}
Put $z_0=0$ and $z_b=S_b^{1/p^b}\in \calK$ for $b\geq1$. Choose a normal projective variety over $C$ with function field $\calK$, and an effective divisor $E$ on it that bounds the poles of all entries of $g$. The poles of $a_jg^{p^j}$ are bounded by $p^jE$, so those of $S_b$ are bounded by $p^{b-1}E$ and those of $z_b$ by $E$. Hence all $z_b$ lie in the space of global sections of the coherent sheaf associated with $E$, which is finite dimensional over $C$ \cite[Theorem~II.5.19]{hartshorne1977}. Choose a basis, written as a column $\omega$, and write $z_b=\delta_b\,\omega$ with $\delta_b\in C^{1\times\dim}$ and $\delta_0=0$. Since $S_{b+1}=S_b+a_bg^{p^b}$, taking $p^b$-th roots gives
\begin{equation*}
    z_{b+1}^p=z_b+a_b^{1/p^b}g.
\end{equation*}
In terms of operators, this says that the row $\rho_b=\bigl[a_b^{1/p^b},\ \delta_b-\mathrm{Fr}\,\delta_{b+1}\bigr]$ over $C[\mathrm{Fr}]$ annihilates the column $(g,\omega)$. All these rows lie in a finite-dimensional $C$-vector space, so we may choose finitely many of them that span all the others over $C$. Since $\mathrm{Fr}^b a_b^{1/p^b}=a_b\mathrm{Fr}^b$, the sum $\sum_{b\geq0}\mathrm{Fr}^b\rho_b$ converges and telescopes to $[A_*,\ \delta_0]=[A_*,0]$. It follows that $[A_*,0]$ is a left $C[[\mathrm{Fr}]]$-linear combination of the chosen rows.

It remains to eliminate the columns belonging to $\omega$. Consider the left vector space spanned by the chosen rows over the division ring of fractions of $C[\mathrm{Fr}]$, and its subspace of rows whose $\omega$-part vanishes. Gaussian elimination gives a basis of this subspace, and after clearing left denominators we may take it to consist of polynomial rows $[\rho,0]$. Since Gaussian elimination commutes with the extension of scalars to $\calD$, the same rows span the corresponding subspace over $\calD$, which contains $[A_*,0]$. For each such row there are a nonzero $s\in C[\mathrm{Fr}]$ and elements $t_j\in C[\mathrm{Fr}]$ with $s[\rho,0]=\sum_jt_j\rho_j$, where the $\rho_j$ are among the chosen rows annihilating $(g,\omega)$. Hence $s(\rho g)=0$, so $\rho g$ is a root of a nonzero additive polynomial over $C$. It is therefore algebraic over $C$, and since $C$ is algebraically closed, it lies in $C$. As $\rho g$ also lies in the maximal ideal of $S$, it vanishes.
\end{proof}

\subsection{The differential bound}

Consider the inverse limit of additive groups
\begin{equation*}
    \widehat \calK=\varprojlim_{b\geq1}\calK/\calK^{p^b},
    \qquad
    H=\ker\bigl(\widehat \calK\to\widehat L\bigr),
\end{equation*}
where $\widehat L$ is defined in the same way. An element of $\widehat \calK$ is represented by a sequence $(s_b)_{b\geq1}$ of elements of $\calK$ with $s_{b+1}-s_b\in \calK^{p^b}$, and it lies in $H$ if $s_b\in L^{p^b}$ for every $b$. The $p$-th power map acts on $\widehat \calK$ by $(s_b)\mapsto(s_{b-1}^p)$, with $s_0=0$, and its $b$-th power kills the first $b$ components. Hence $C[[\mathrm{Fr}]]$ acts on $\widehat \calK$, and $H$ is a submodule.

\begin{lemma}\label{lem:differential}
The differentials $ds_1\in\Omega_{\calK/C}$ of the first components of the elements of $H$ span a $C$-vector space of dimension at most $d-h$. Moreover, an element of $H$ has $ds_1=0$ if and only if it lies in $\mathrm{Fr}\,H$.
\end{lemma}

\begin{proof}
For $b\geq1$, let $\calK_b=\calK\cap L^{p^b}$. Then $\calK^{p^b}\subseteq \calK_b\subseteq \calK$, so $\calK_b$ is finitely generated over $C$ of transcendence degree $d$, and $\Omega_{\calK_b/C}$ has dimension $d$ over $\calK_b$ because $C$ is perfect. The natural map
\begin{equation*}
    \Omega_{\calK_b/C}\otimes_{\calK_b}L^{p^b}\longrightarrow\Omega_{L^{p^b}/C}
\end{equation*}
is surjective, since $g^{p^b}$ has entries in $\calK_b$ and their differentials span the target by Lemma~\ref{lem:formal-families}(c) transported by the $p^b$-th power map. The target has dimension $h$, so the kernel has dimension $d-h$. For an element of $H$, the component $s_{b+1}$ lies in $\calK_b$, and its differential lies in the kernel because $s_{b+1}\in L^{p^{b+1}}$. Moreover $s_{b+1}-s_1\in \calK^p$, so $ds_{b+1}$ and $ds_1$ have the same image in $\Omega_{\calK/C}\otimes_KL$.

It follows that any $d-h+1$ of the differentials $ds_1$ are linearly dependent over $L^{p^b}$, for every $b$. To see that they are dependent over $C$, express them in a fixed basis of $\Omega_{\calK/C}$ over $\calK$. A maximal subfamily that is linearly independent over $L^{p^b}$ stabilizes for large $b$, because these fields decrease and the ranks are bounded. The coefficients expressing the remaining vectors in terms of this subfamily are then unique, so they lie in $\bigcap_bL^{p^b}=C$ by Lemma~\ref{lem:formal-families}(b).

Finally, $ds_1=0$ if and only if $s_1\in \calK^p$. In that case the sequence $(s_{b+1}^{1/p})_{b\geq1}$ represents an element of $H$ whose image under $\mathrm{Fr}$ is the given element. Conversely, the first component of an element of $\mathrm{Fr}\,H$ vanishes.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:criterion}}

Suppose that $d<m+h$. A row $A_*=\sum_ja_j\mathrm{Fr}^j$ over $C[[\mathrm{Fr}]]$ with $A_*g=0$ in $S$ defines an element $\iota(A_*)$ of $H$, represented by the partial sums $s_b=\sum_{j<b}a_jg^{p^j}$. Indeed, $s_{b+1}-s_b=(a_b^{1/p^b}g)^{p^b}\in \calK^{p^b}$, and $s_b=-\bigl(\sum_{j\geq b}a_j^{1/p^b}g^{p^{j-b}}\bigr)^{p^b}$ lies in $S^{p^b}$. The map $\iota$ is $C[[\mathrm{Fr}]]$-linear.

Choose elements $\eta_1,\ldots,\eta_c\in H$ whose first differentials form a basis of the space in Lemma~\ref{lem:differential}, so that $c\leq d-h<m$. Every element of $H$ is a $C[[\mathrm{Fr}]]$-linear combination of $\eta_1,\ldots,\eta_c$. Indeed, subtracting a $C$-linear combination of the $\eta_i$ with the same first differential leaves an element of $\mathrm{Fr}\,H$ by Lemma~\ref{lem:differential}, and repeating this with the quotient by $\mathrm{Fr}$ produces the coefficients one power of $\mathrm{Fr}$ at a time. The process converges because after $b$ steps the error lies in $\mathrm{Fr}^bH$, whose first $b$ components vanish.

The $m$ rows of the matrix $[F\ \ {-I_m}]$ annihilate $g$, so their images under $\iota$ are combinations of $\eta_1,\ldots,\eta_c$, with an $m\times c$ coefficient matrix over $C[[\mathrm{Fr}]]$. Since $c<m$, this matrix has a nonzero left null row over $\calD$, and after multiplying by a power of $\mathrm{Fr}$ we obtain a nonzero row $B$ over $C[[\mathrm{Fr}]]$ such that $\iota([BF,\ -B])=0$. This means that the partial sums of $[BF,\ -B]$ on $g$ lie in $\calK^{p^b}$ for every $b$. By Lemma~\ref{lem:finite-equations}, there are polynomial rows annihilating $g$ whose left $\calD$-span contains $[BF,\ -B]$. Choose a maximal left linearly independent subfamily and stack it as $[P\ Q]$, of rank $s$. Then $[BF,\ -B]=J[P\ Q]$ for some row $J$ over $\calD$, which is nonzero since $B\neq0$. Hence $JQ=-B$ and $JP=BF$, so that $J(P+QF)=0$ and $P+QF$ has rank less than $s$.

By the rank condition, some $c\in\calB$ lies in the row space of $P+QF$. Multiplying by a power of $\mathrm{Fr}$, we find that $\mathrm{Fr}^ac=Y(P+QF)$ for some row $Y$ over $C[[\mathrm{Fr}]]$. Applying both sides to $u$ and using $(P+QF)u=Pu+Q(Fu)=[P\ Q]g=0$, we obtain $(cu)^{p^a}=0$, so $cu=0$. This contradicts the freeness of $u$, and proves Proposition~\ref{prop:criterion}. \qed

\section{Primes with prescribed Frobenius}\label{sec:chebotarev}

The arithmetic part of the proof needs many primes of $A$ of a given degree whose Frobenius in a fixed Galois extension is prescribed. In this section we state the precise form of the Chebotarev density theorem that we use.

Let $K$ be a finite Galois extension of $k$ with group $G$, and let $\calO_K$ be the integral closure of $A$ in $K$. For a monic irreducible polynomial $\pi\in A$ of degree $N$ that is unramified in $K$, and a prime $\mathfrak P$ of $\calO_K$ above $\pi$, the Frobenius element of $\mathfrak P$ is the unique $\sigma\in G$ such that
\begin{equation*}
    \sigma(y)\equiv y^{q^N}\pmod{\mathfrak P}\qquad\text{for all }y\in\calO_K.
\end{equation*}
For $\sigma\in G$ and $N\geq1$, let $\Pi_N(K,\sigma)$ be the set of monic irreducible $\pi\in A$ of degree $N$, unramified in $K$, that have a prime above them with Frobenius element $\sigma$.

\begin{proposition}\label{prop:chebotarev}
For every finite Galois extension $K/k$ and every $\sigma\in\operatorname{Gal}(K/k)$, there are a constant $c>0$ and an arithmetic progression of integers $N$ such that $|\Pi_N(K,\sigma)|\geq c\,q^N/N$ for every sufficiently large $N$ in the progression.
\end{proposition}

\begin{proof}
Let $\bbF_{q^\nu}$ be the algebraic closure of $\bbF_q$ in $K$. The restriction of $\sigma$ to $\bbF_{q^\nu}$ is a power $x\mapsto x^{q^{n_0}}$ of the Frobenius. Let $\calC$ be the conjugacy class of $\sigma$ in $G$. The Chebotarev density theorem for function fields \cite{reichardt1936}, in the explicit form of \cite[Proposition~6.4.8]{friedjarden2008}, see also \cite[formula~(5)]{barysoroker2020}, states that for $N\equiv n_0\pmod\nu$ the number of monic irreducible $\pi$ of degree $N$, unramified in $K$, whose Frobenius class is $\calC$ equals
\begin{equation*}
    \frac{|\calC|}{|G|}\,\nu\,\frac{q^N}{N}+O_K\Bigl(\frac{q^{N/2}}{N}\Bigr).
\end{equation*}
For such $\pi$, the Frobenius elements of the primes above $\pi$ form the class $\calC$, so one of them is $\sigma$. Hence the proposition holds with $c=\nu|\calC|/(2|G|)$ on the progression $N\equiv n_0\pmod\nu$.
\end{proof}

For $N\not\equiv n_0\pmod\nu$, the set $\Pi_N(K,\sigma)$ is empty, since the Frobenius element of a prime of degree $N$ restricts to $x\mapsto x^{q^N}$ on the constant field. This is why the count is only needed, and only available, along a progression. In the formalization, Proposition~\ref{prop:chebotarev} is proved from scratch. The proof reduces it, by twisting with the constant field extension, to counting points on curves over finite fields, which is done with the rationality of the zeta function and an estimate for its zeros.

\section{Principal parts at primes of large degree}\label{sec:separation}

This section contains the arithmetic heart of the proof. We show that a sum of $p$-power combinations of principal parts of the reciprocal factorials $1/D_{r,h}$ and their hyperderivatives can only be integral at all primes of large degree if its top coefficients vanish identically. The precise statement is Proposition~\ref{prop:separation} below, and it is used in Section~\ref{sec:proof} to verify the rank condition.

\subsection{The first pole of the reciprocal factorials}

Let $\pi\in A$ be monic irreducible of degree $N$, and let $\lambda$ be a root of $\pi$ in $\bbF_{q^N}$. The completion of $k$ at $\pi$ is the field of Laurent series $\bbF_{q^N}((s))$ in the uniformizer $s=\theta-\lambda$, where $\bbF_{q^N}$ is embedded as the field of constants, and we denote by $v_\pi$ the valuation with $v_\pi(s)=1$. An element of a finite extension of this field is called integral if its valuation is nonnegative. For $r\mid N$, let $\pi_r$ be the minimal polynomial of $\lambda$ over $\bbF_{q^r}$, which has degree $N/r$, and put
\begin{equation*}
    d_{r,N}=D_{r,N/r}^{-1}.
\end{equation*}

\begin{lemma}\label{lem:principal-part}
Let $r\geq1$.
\begin{enumerate}
    \item[(a)] If $rh<\operatorname{lcm}(r,N)$, then $D_{r,h}$ is a unit at $\pi$.
    \item[(b)] If $r\mid N$, then for every $b\geq0$,
    \begin{equation*}
        \partial_\theta^{[b]}d_{r,N}=\frac{(-1)^{b+1}}{\pi_r'(\lambda)}\,s^{-b-1}+(\text{an integral element}).
    \end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A factor $T_h-T_j=\theta^{q^{rh}}-\theta^{q^{rj}}$ of $D_{r,h}$ vanishes at $\lambda$ if and only if $\lambda^{q^{r(h-j)}}=\lambda$, that is, if and only if $N$ divides $r(h-j)$. For $0\leq j<h$ and $rh<\operatorname{lcm}(r,N)$ this does not happen.

(b) Write $h=N/r$. Separating the factor with $j=0$ in the definition of $D_{r,h}$ gives
\begin{equation*}
    D_{r,h}=(\theta^{q^N}-\theta)\,U_{r,N},
    \qquad
    U_{r,N}=\prod_{i=1}^{h-1}\bigl(\theta^{q^N}-\theta^{q^{ri}}\bigr).
\end{equation*}
Since $\lambda^{q^N}=\lambda$, we have $\theta^{q^N}-\theta=s^{q^N}-s$. The unit $U_{r,N}$ has residue $\prod_{i=1}^{h-1}(\lambda-\lambda^{q^{ri}})$, which equals $\pi_r'(\lambda)$ because $\pi_r=\prod_{i=0}^{h-1}(\theta-\lambda^{q^{ri}})$. Hence $d_{r,N}=-\pi_r'(\lambda)^{-1}s^{-1}+y$ with $y$ integral. The hyperderivatives are computed by the substitution $\theta\mapsto\theta+w$, that is, $s\mapsto s+w$, which maps integral elements to power series in $w$ with integral coefficients. The coefficient of $w^b$ in $-\pi_r'(\lambda)^{-1}(s+w)^{-1}$ is $(-1)^{b+1}\pi_r'(\lambda)^{-1}s^{-b-1}$.
\end{proof}

\subsection{Local expansions of algebraic elements}

Let $K/k$ be a finite Galois extension and let $e$ be a power of $p$. Every element $a\in K^{1/e}$ has a local expansion at the primes of large degree, which is described by the hyperderivatives of $a^e$. Since $K/k$ is separable, the substitution $\theta\mapsto\theta+w$ extends uniquely to a ring homomorphism $K\to K[[w]]$, and we write $\partial_\theta^{[j]}$ for the corresponding hyperderivatives on $K$. For $a\in K^{1/e}$ and $j\geq0$, put
\begin{equation*}
    a[j]=\bigl(\partial_\theta^{[j]}(a^e)\bigr)^{1/e}\in K^{1/e}.
\end{equation*}
At a prime $\mathfrak P$ of $\calO_K$ above $\pi$ that is unramified over $k$, the completion of $K^{1/e}$ is the field of Laurent series in $s^{1/e}$ over the residue field of $\mathfrak P$. For an element $c$ of the residue field we write $\overline{c}$ also for its constant lift.

\begin{lemma}\label{lem:local-jets}
Let $a\in K^{1/e}$ and $B\geq1$. For all but finitely many monic irreducible $\pi\in A$ and every prime $\mathfrak P$ above $\pi$, the element $a$ is integral at $\mathfrak P$ and
\begin{equation*}
    a\equiv\sum_{0\leq j<eB}\overline{a[j]}\;s^{j/e}\pmod{s^B}.
\end{equation*}
Moreover, if $\mathfrak P$ has Frobenius element $\sigma$ and $q^N\geq eB$, then $c^{q^N}\equiv\overline{\sigma(c)}\pmod{s^B}$ for every $c\in K^{1/e}$ integral at $\mathfrak P$.
\end{lemma}

\begin{proof}
It suffices to treat $a^e\in K$ with precision $eB$, and then take $e$-th roots. Choose a primitive element $\alpha$ of $K/k$ that is integral over $A$, and exclude the finitely many primes dividing the discriminant of its minimal polynomial $\mu$ or the denominators of the coordinates of $a^e$ in the basis $1,\alpha,\alpha^2,\ldots$. At a remaining prime $\mathfrak P$, the residue $\overline\alpha$ is a simple root of $\mu(\lambda,X)$. The expansion $\sum_j\partial_\theta^{[j]}(\alpha)w^j$ is the unique power series root of $\mu(\theta+w,X)$ with constant term $\alpha$, and its reduction at $\mathfrak P$, evaluated at $w=s$, is the unique root of $\mu$ in the completion with residue $\overline\alpha$, namely $\alpha$ itself, by Hensel's lemma. Polynomial expressions in $\alpha$ with coefficients in the localization of $A$ at $\pi$ inherit the expansion, which proves the first assertion. For the second, write $c\equiv\sum_jc_js^{j/e}$. Then $c^{q^N}\equiv c_0^{q^N}\pmod{s^{q^N/e}}$, and $c_0^{q^N}$ is the residue of $c^{q^N}$, which equals the residue of $\sigma(c)$ by the definition of the Frobenius element, extended to $K^{1/e}$ by uniqueness of $e$-th roots.
\end{proof}

\subsection{Counting conjugate factors}

The proof of Proposition~\ref{prop:separation} produces, at many primes $\pi$, a divisibility relation between a factor of $\pi$ over a constant field extension and a fixed polynomial evaluated at its conjugates. The next lemma shows that such relations are rare. For a polynomial $g$ over $\bbF_{q^l}$, we write $g^{(a)}$ for the polynomial obtained by raising its coefficients to the power $q^a$, and $g'$ for its derivative.

\begin{lemma}\label{lem:count}
Let $l\geq1$ and let $G\in\bbF_{q^l}[\theta,Z_0,\ldots,Z_{l-1}]$ be a nonzero polynomial. For $N$ divisible by $l$, let $E_N$ be the set of monic irreducible $\pi\in A$ of degree $N$ that have a monic factor $g$ of degree $N/l$ over $\bbF_{q^l}$ dividing
\begin{equation*}
    G\bigl(\theta,\ g',\ g^{(1)}-g,\ \ldots,\ g^{(l-1)}-g\bigr).
\end{equation*}
Then $|E_N|=o(q^N/N)$ as $N\to\infty$ through multiples of $l$.
\end{lemma}

\begin{proof}
Put $v=N/l$. We count monic polynomials $g$ of degree $v$ over $\bbF_{q^l}$ instead of primes $\pi$, since $\pi$ is determined by $g$. Choose a basis $1,\eta_1,\ldots,\eta_{l-1}$ of $\bbF_{q^l}$ over $\bbF_q$ and write
\begin{equation*}
    g=\theta^v+b_0+\sum_{j=1}^{l-1}\eta_jb_j,\qquad b_j\in\bbF_q[\theta],\quad\deg b_j<v.
\end{equation*}
Then $g^{(a)}-g=\sum_{j\geq1}(\eta_j^{q^a}-\eta_j)b_j$ for $1\leq a<l$. The matrix $(\eta_j^{q^a}-\eta_j)_{1\leq a,j<l}$ is invertible, since it is obtained from the Moore matrix of the basis by subtracting the first row. Hence, if $H$ is a nonzero polynomial over $\bbF_{q^l}(\theta)$ in the variables $Z_1,\ldots,Z_{l-1}$, then substituting $Z_a=g^{(a)}-g$ turns $H$ into a nonzero polynomial in $b_1,\ldots,b_{l-1}$ of the same degree. The derivative $g'=v\theta^{v-1}+b_0'+\sum_j\eta_jb_j'$ depends on $b_0$ only through $b_0'$, and the map $b_0\mapsto b_0'$ has fibres of the same size $q^{\lceil v/p\rceil}$.

Expand $G$ in powers of $Z_0$ and let $G_0$ be the leading coefficient, a nonzero polynomial in $\theta,Z_1,\ldots,Z_{l-1}$. After the substitution above, $G_0$ becomes a nonzero polynomial in $b_1,\ldots,b_{l-1}$ over $\bbF_{q^l}(\theta)$, of degree bounded in terms of $G$. Each $b_j$ ranges over the $q^v$ polynomials over $\bbF_q$ of degree less than $v$, so by the Schwartz-Zippel lemma, $G_0$ vanishes at $(\theta,g^{(1)}-g,\ldots)$ for at most a fraction $O_G(q^{-v})$ of the choices of $b_1,\ldots,b_{l-1}$. For the other choices, the evaluated polynomial is identically zero for at most $\deg_{Z_0}G$ values of $g'$, hence for at most a fraction $O_G(q^{-(v-\lceil v/p\rceil)})$ of the choices of $b_0$. In total, the evaluation vanishes identically for $O_G(q^{N-v+\lceil v/p\rceil})$ polynomials $g$, which is $o(q^N/N)$.

If the evaluation is not identically zero, it is a nonzero polynomial in $\theta$ of degree $O_G(v)$, so it has $O_G(1)$ monic irreducible factors of degree $v$. Each choice of $b_1,\ldots,b_{l-1}$ and of $b_0'$ therefore contributes $O_G(1)$ polynomials $g$, and there are $q^{N-\lceil v/p\rceil}$ such choices. This is again $o(q^N/N)$.
\end{proof}

\subsection{Simultaneous separation}

Let $\overline k_C$ denote the algebraic closure of $k$ in $C$. We now state the main result of this section. It concerns finitely many ranks and orders of differentiation at once, and its conclusion is formulated with tensor products over the fields $k_r$.

\begin{proposition}\label{prop:separation}
Let $R$ be a finite set of positive integers and, for $r\in R$, let $b_r\geq0$ be an integer. Let $a_{rib\nu},c_{rib\nu}\in\overline k_C$ be finitely many elements, indexed by $r\in R$, $i\geq0$, $0\leq b\leq b_r$ and $\nu$. Suppose that for all sufficiently large $N$, all monic irreducible $\pi$ of degree $N$ and all places above $\pi$ of a finite extension of $k$ containing these elements, the element
\begin{equation}\label{eq:joint}
    \sum_{r\in R,\ r\mid N}\ \sum_{i\geq0}\Bigl(\sum_{b=0}^{b_r}\bigl(\partial_\theta^{[b]}d_{r,N}\bigr)\sum_\nu a_{rib\nu}\,c_{rib\nu}^{q^N}\Bigr)^{p^i}
\end{equation}
is integral. Then for all $r\in R$ and $i\geq0$,
\begin{equation*}
    \sum_\nu a_{rib_r\nu}\otimes c_{rib_r\nu}=0\qquad\text{in }\overline k_C\otimes_{k_r}\overline k_C.
\end{equation*}
\end{proposition}

\begin{proof}
Let $K\subseteq\overline k_C$ be a finite Galois extension of $k$ containing $\bbF_{q^{l_0}}$, where $l_0$ is the least common multiple of the elements of $R$, and a power $e$ of $p$ such that all $a_{rib\nu}$ and $c_{rib\nu}$ lie in $K^{1/e}$. The elements $\theta^{j/e}$ with $0\leq j<e$ form a basis of $K^{1/e}$ over $K$.

Suppose that the conclusion fails for some pair $(r,i)$, and write $a_\nu=a_{rib_r\nu}$ and $c_\nu=c_{rib_r\nu}$. We first find $\sigma\in\operatorname{Gal}(K/k_r)$ such that
\begin{equation}\label{eq:detect}
    \sum_\nu a_\nu[j]\,\sigma(c_\nu)\neq0\qquad\text{for some }0\leq j<e.
\end{equation}
Write $a_\nu=\sum_{t<e}\alpha_{\nu t}\theta^{t/e}$ with $\alpha_{\nu t}\in K$. By \eqref{eq:hasse-frobenius} and the binomial formula, the elements $\sum_\nu a_\nu[j]\sigma(c_\nu)$ for $j<e$ are obtained from the elements $\sum_\nu\alpha_{\nu t}\sigma(c_\nu)$ for $t<e$ by a triangular matrix with diagonal entries $1$. If all of them vanished for every $\sigma$, then $\sum_\nu\alpha_{\nu t}\otimes c_\nu=0$ for every $t$, because $K\otimes_{k_r}\overline k_C$ is isomorphic to the product of copies of $\overline k_C$ indexed by $\operatorname{Gal}(K/k_r)$. Recombining the $\alpha_{\nu t}$ would give $\sum_\nu a_\nu\otimes c_\nu=0$, a contradiction.

Fix such a $\sigma$, and restrict $N$ to the progression of Proposition~\ref{prop:chebotarev} for $K$ and $\sigma$. On this progression, the $q^N$-th power map agrees with $\sigma$ on the constant field $\bbF_{q^{l_0}}$, so $r\mid N$ because $\sigma$ fixes $\bbF_{q^r}$, and the set of ranks $t\in R$ with $t\mid N$ is the same for all $N$. Let $l$ be the least common multiple of these active ranks.

Let $\pi\in\Pi_N(K,\sigma)$ and let $\mathfrak P$ be a prime above $\pi$ with Frobenius element $\sigma$. By Lemmas~\ref{lem:principal-part} and~\ref{lem:local-jets}, with $B=1+\max_tb_t$, for $N$ large the negative powers of $s$ in the inner sum of \eqref{eq:joint} for an active rank $t$ and an index $i$ are
\begin{equation*}
    \sum_{\rho>0}\frac{\overline{J_{ti\rho}}}{\pi_t'(\lambda)}\,s^{-\rho},
    \qquad
    J_{ti\rho}=\sum_{\substack{b,j,\nu\\ b+1-j/e=\rho}}(-1)^{b+1}a_{tib\nu}[j]\,\sigma(c_{tib\nu}).
\end{equation*}
The elements $J_{ti\rho}$ lie in $K^{1/e}$ and do not depend on $\pi$. By \eqref{eq:detect}, at the pair $(r,i)$ some $J_{ri\rho}$ with $\rho>b_r$ is nonzero, since only the terms with $b=b_r$ contribute to such $\rho$. After excluding finitely many primes, every nonzero $J_{ti\rho}$ has nonzero residue. For each active pair $(t,i)$ with some $J_{ti\rho}\neq0$, keep only the largest such $\rho$, and let $\mathcal J$ be the nonempty set of triples $(t,i,\rho)$ for which $p^i\rho$ is maximal. The term $s^{-p^i\rho}$ of largest pole order in \eqref{eq:joint} must cancel, which gives
\begin{equation}\label{eq:collision}
    \sum_{(t,i,\rho)\in\mathcal J}\Bigl(\frac{\overline{J_{ti\rho}}}{\pi_t'(\lambda)}\Bigr)^{p^i}=0.
\end{equation}

We now interpret \eqref{eq:collision} as a divisibility as in Lemma~\ref{lem:count}. Let $g$ be the minimal polynomial of $\lambda$ over $\bbF_{q^l}$, a monic factor of $\pi$ of degree $N/l$. For every active $t$,
\begin{equation*}
    \pi_t=\prod_{\substack{0\leq a<l\\ t\mid a}}g^{(a)},
    \qquad
    \pi_t'(\lambda)=g'(\lambda)\prod_{\substack{0<a<l\\ t\mid a}}\bigl(g^{(a)}-g\bigr)(\lambda).
\end{equation*}
Introduce variables $Z_0,\ldots,Z_{l-1}$ and associate with $(t,i)$ the monomial $\bigl(Z_0\prod_{0<a<l,\,t\mid a}Z_a\bigr)^{p^i}$. These monomials are distinct for distinct pairs: the exponent of $Z_0$ determines $i$, and the set of indices $a$ that occur determines $t$. Multiplying \eqref{eq:collision} by the product of all these monomials evaluated at $(g'(\lambda),(g^{(a)}-g)(\lambda))$ shows that $\lambda$ is a root of the evaluation of a polynomial $G_1$ with coefficients in $K^{1/e}$ in the variables $Z_a$. The polynomial $G_1$ is nonzero, because its monomials are distinct and its coefficients are the nonzero elements $J_{ti\rho}^{p^i}$. Let $G$ be the norm of $G_1$ from $K^{1/e}(\theta)$ to $\bbF_{q^l}(\theta)$, with the variables $Z_a$ fixed, multiplied by a fixed polynomial in $\theta$ to clear denominators. Then $G$ is a nonzero polynomial in $\bbF_{q^l}[\theta,Z_0,\ldots,Z_{l-1}]$. Since the norm is the product of the conjugates of $G_1$, which are integral at $\mathfrak P$ outside finitely many primes, and one of these conjugates vanishes at $\lambda$, the factor $g$ divides $G(\theta,g',g^{(1)}-g,\ldots,g^{(l-1)}-g)$.

We have shown that, for all large $N$ in the progression, every element of $\Pi_N(K,\sigma)$ outside a fixed finite set lies in the set $E_N$ of Lemma~\ref{lem:count}. This contradicts Proposition~\ref{prop:chebotarev}, since $|\Pi_N(K,\sigma)|\geq cq^N/N$ and $|E_N|=o(q^N/N)$.
\end{proof}

\section{Proof of the main theorems}\label{sec:proof}

In this section we verify the rank condition of Definition~\ref{def:rank-condition} for the exponentials of Theorem~\ref{thm:main}, and deduce Theorems~\ref{thm:carlitz} and~\ref{thm:main}.

\subsection{The block operators}

Recall that $q=p^f$. For $r\geq1$ and $j\geq0$, the series $e_r^{[j]}$ is additive, and we denote by
\begin{equation*}
    \calE_{r,j}=\sum_{h\geq0}\partial_\theta^{[j]}\bigl(D_{r,h}^{-1}\bigr)\,\mathrm{Fr}^{frh}\in k[[\mathrm{Fr}]]
\end{equation*}
the corresponding skew series. In the setting of Theorem~\ref{thm:main}, assume first that the inputs of each block are linearly independent over $k_{r_i}$, so that $\rho_i=|I_i|$. Let $F$ be the matrix with one row for each output $e_{r_i}^{[j]}(x_\nu)$, with $\nu\in I_i$ and $0\leq j\leq N_i$, whose only nonzero entry is $\calE_{r_i,j}$ in the column of $x_\nu$. Let $\calB$ be the set of nonzero rows $c\in C^{1\times n}$ that are supported in a single block $I_i$ and have entries in $k_{r_i}$. Then the inputs $u=(x_1,\ldots,x_n)$ are free in the sense of Section~\ref{sec:reduction}, and $Fu$ is the column of all outputs.

\begin{proposition}\label{prop:rank-condition}
The pair $(F,\calB)$ satisfies the rank condition.
\end{proposition}

Proposition~\ref{prop:criterion} and Proposition~\ref{prop:rank-condition} give Theorem~\ref{thm:main} when the blocks are independent, since the number of outputs is $\sum_i(N_i+1)|I_i|$. The rest of this subsection and the next three prove Proposition~\ref{prop:rank-condition}.

Let $P,Q$ be polynomial matrices such that $[P\ Q]$ has $s$ rows and rank $s$, and suppose that $\calM=P+QF$ has rank $\ell<s$. Group the columns of $Q$ according to the outputs, so that
\begin{equation*}
    \calM=P+\sum_{i}\sum_{j=0}^{N_i}Q_{i,j}\,\calE_{r_i,j}\,S_i,
\end{equation*}
where $S_i$ is the matrix selecting the coordinates of block $I_i$, and $\calE_{r_i,j}$ acts diagonally. Choose an invertible $\ell\times\ell$ submatrix of $\calM$, and let $G$ be the matrix obtained by placing its inverse in the transposed position of a zero matrix of the size of $\calM^{\mathsf T}$. Then $\calM G\calM=\calM$ and $G\calM G=G$. Choose $a\geq0$ such that
\begin{equation*}
    \Lambda=\mathrm{Fr}^a(I_s-\calM G)
    \qquad\text{and}\qquad
    \Upsilon=(I_n-G\calM)\,\mathrm{Fr}^a
\end{equation*}
have nonnegative order. Then $\Lambda \calM=0$ and $\calM\Upsilon=0$, and $\Lambda\neq0$ because $\calM G$ has rank $\ell<s$. If $\Lambda Q_{i,j}=0$ for all $i,j$, then also $\Lambda P=\Lambda \calM=0$, contradicting the fact that $[P\ Q]$ has rank $s$. Hence some product $\Lambda Q_{i,j}$ is nonzero. For each block with a nonzero product, let $b_i$ be the largest $j$ with $\Lambda Q_{i,j}\neq0$. The other blocks play no role in what follows. The row $\Lambda$ is a left annihilator of $\calM$, and the column $\Upsilon$ a right annihilator. The rank condition will follow once we show that every row of $\Upsilon$ restricted to some block is killed by a nonzero row over $k_{r_i}$.

\subsection{Truncation and the first pole}

Assume in this subsection and the next that all coefficients of $P$ and $Q$ are algebraic over $k$. Let $N$ be large, put $h_0=fN$, and let $F_0$ be the matrix obtained by truncating every entry of $F$ below $\mathrm{Fr}$-degree $h_0$. Let $\calM_0=P+QF_0$, and let $G_0,\Lambda_0,\Upsilon_0$ be defined from $\calM_0$ with the same choice of $\ell\times\ell$ submatrix. Since $\calM-\calM_0$ has order at least $h_0$, the inverse of the chosen submatrix changes by a matrix of order at least $h_0-c_1$ for a constant $c_1$, by the geometric series. Hence $\Lambda-\Lambda_0$ and $\Upsilon-\Upsilon_0$ have order at least $h_0-c_1$.

The coefficients of $F_0$ involve only the factorials $D_{r,h}$ with $frh<h_0$, that is, $rh<N$, which are units at every prime of degree $N$ by Lemma~\ref{lem:principal-part}(a), and their hyperderivatives, which are then integral. The matrices $G_0,\Lambda_0,\Upsilon_0$ are obtained from $\calM_0$ by a fixed finite sequence of field operations in $\calD$, in which the leading coefficients of the pivots are the same as for $\calM$ once $N$ is large. Excluding the finitely many primes at which one of these leading coefficients is not a unit, all coefficients of $\calM_0$, $\Lambda_0$ and $\Upsilon_0$ are integral at all places above all primes of degree $N$. Here we use that inverting a skew Laurent series whose coefficients are integral and whose leading coefficient is a unit only involves integral coefficients, since the $p$-th power map and its inverse preserve integrality.

Although $\calM_0$ may have larger rank than $\calM$, we have $\Lambda_0\calM\Upsilon_0=(\Lambda_0-\Lambda)\calM(\Upsilon_0-\Upsilon)$, which has order at least $2h_0-c_2$. Therefore, modulo matrices of order at least $2h_0-c_3$,
\begin{equation}\label{eq:schur}
    \Lambda Q(F-F_0)\Upsilon\equiv\Lambda_0(\calM-\calM_0)\Upsilon_0=\Lambda_0\calM\Upsilon_0-\Lambda_0\calM_0\Upsilon_0\equiv-\Lambda_0\calM_0\Upsilon_0,
\end{equation}
where the first congruence uses that $\calM-\calM_0$ has order at least $h_0$. In particular, for every fixed $v\geq0$, the coefficient of $\mathrm{Fr}^{h_0+v}$ on the left side of \eqref{eq:schur} is integral at all places above all primes of degree $N$, for $N$ large.

\subsection{The tail of the exponentials}

We now compute the coefficients of $F-F_0$ just above the truncation degree. For $r\nmid N$, the first coefficient of $\calE_{r,j}$ that can fail to be integral at a prime of degree $N$ occurs in degree $f\operatorname{lcm}(r,N)\geq2h_0$, by Lemma~\ref{lem:principal-part}(a). Let $r\mid N$ and $a'\geq0$. By \eqref{eq:factorial-shift},
\begin{equation*}
    D_{r,N/r+a'}=d_{r,N}^{-q^{ra'}}K_{a'}\bigl(T_{N/r+a'}\bigr),
\end{equation*}
and since $v_\pi(T_{N/r+a'}-T_{a'})=q^{ra'}$, the value $K_{a'}(T_{N/r+a'})$ is congruent to $K_{a'}(T_{a'})=D_{r,a'}$ to high order. Since $v_\pi(d_{r,N})=-1$, it follows that
\begin{equation*}
    D_{r,N/r+a'}^{-1}-D_{r,a'}^{-1}d_{r,N}^{q^{ra'}}
\end{equation*}
is integral. Applying the Leibniz rule and \eqref{eq:hasse-frobenius} to the product $D_{r,a'}^{-1}d_{r,N}^{q^{ra'}}$, define the skew polynomials
\begin{equation*}
    V_{r,j,b}=\sum_{\substack{a'\geq0\\ q^{ra'}b\leq j}}\partial_\theta^{[j-q^{ra'}b]}\bigl(D_{r,a'}^{-1}\bigr)\,\mathrm{Fr}^{fra'},
\end{equation*}
so that $V_{r,j,0}=\calE_{r,j}$ and $V_{r,j,j}=1$ for $j>0$. Then, in any fixed number of degrees above $h_0$, the tail of $\calE_{r,j}$ agrees up to integral coefficients with
\begin{equation*}
    \sum_{b=0}^{j}V_{r,j,b}\,\bigl(\partial_\theta^{[b]}d_{r,N}\bigr)\,\mathrm{Fr}^{h_0}.
\end{equation*}

For each retained block $i$ and $0\leq b\leq b_i$, put $U^{i,b}=\sum_{j\geq b}\Lambda Q_{i,j}V_{r_i,j,b}$, and write $U^{i,b}_\iota$ and $\Upsilon_\kappa$ for the coefficients of $\mathrm{Fr}^\iota$ and $\mathrm{Fr}^\kappa$ in $U^{i,b}$ and $\Upsilon$. By the choice of $b_i$, the operator $U^{i,b_i}=\Lambda Q_{i,b_i}V_{r_i,b_i,b_i}$ is nonzero, since $V_{r_i,b_i,b_i}$ is $1$ or the invertible series $\calE_{r_i,0}$. Inserting the tail expansion into \eqref{eq:schur} and moving all scalars to the right of the powers of $\mathrm{Fr}$, we find that the coefficient of $\mathrm{Fr}^{h_0+v}$ in position $(\alpha,\beta)$ on the left side of \eqref{eq:schur} is congruent, modulo integral elements, to
\begin{equation*}
    \sum_{r_i\mid N}\ \sum_{\iota+\kappa=v}\Bigl(\sum_{b=0}^{b_i}\bigl(\partial_\theta^{[b]}d_{r_i,N}\bigr)\sum_{\nu\in I_i}\bigl(U^{i,b}_\iota\bigr)_{\alpha\nu}^{p^{-\iota}}\bigl(\Upsilon_\kappa\bigr)_{\nu\beta}^{q^N}\Bigr)^{p^\iota}.
\end{equation*}
This expression has the form \eqref{eq:joint}. Hence Proposition~\ref{prop:separation} gives
\begin{equation}\label{eq:pair}
    \sum_{\nu\in I_i}\bigl(U^{i,b_i}_\iota\bigr)_{\alpha\nu}^{p^{-\iota}}\otimes\bigl(\Upsilon_\kappa\bigr)_{\nu\beta}=0
    \qquad\text{in }\overline k_C\otimes_{k_{r_i}}\overline k_C
\end{equation}
for all retained $i$ and all $\iota,\kappa,\alpha,\beta$.

\subsection{Arbitrary coefficients}

We now remove the assumption that the coefficients of $P$ and $Q$ are algebraic over $k$, and show that \eqref{eq:pair} holds in $C\otimes_{k_{r_i}}C$ in general. Fix $i$. All coefficients of $P$ and $Q$ lie in a finitely generated $k_{r_i}$-subalgebra of $C$. Enlarge it by the inverses of the finitely many leading coefficients of pivots used in the construction of $G$. Then all coefficients of $G$, $\Lambda$ and $\Upsilon$, and of the operators $U^{i,b}$, lie in the perfect closure of a finitely generated domain $B$ over $k_{r_i}$, and the relations $\calM G\calM=\calM$, $\Lambda Q_{i,j}=0$ for $j>b_i$, and $U^{i,b_i}\neq0$ are preserved by every homomorphism $B\to\overline k_C$ under which the chosen leading coefficients remain nonzero. Such a homomorphism extends uniquely to the perfect closure and transforms the whole construction into the corresponding construction over $\overline k_C$, to which the previous subsections apply.

Suppose that a tensor in \eqref{eq:pair} is nonzero in $C\otimes_{k_{r_i}}C$, and enlarge $B$ by its entries. We claim that there is a homomorphism $B\to\overline k_C$ as above that is injective on the finite-dimensional $k_{r_i}$-span $W$ of these entries. Then the specialized tensor is nonzero, contradicting \eqref{eq:pair} over $\overline k_C$. To prove the claim, choose a transcendence basis $\mathbf t$ of the field of fractions of $B$ over $k_{r_i}$. After inverting a nonzero polynomial in $\mathbf t$, the ring $B$ is contained in a free algebra of finite rank over a localization of $k_{r_i}[\mathbf t]$. On this algebra, the norm of every nonzero element of $W$ is nonzero, and by the determinant formula its numerator has degree in $\mathbf t$ bounded independently of the element. Specialize $\mathbf t$ to elements of $\overline k_C$ for which all monomials up to this degree bound, and the denominators of the localization, are linearly independent over $k_{r_i}$. Such values exist, for example suitable powers of an element of sufficiently large degree over $k_{r_i}$. The specialized algebra is nonzero and finite-dimensional over $\overline k_C$, so it has a homomorphism to $\overline k_C$, and every nonzero element of $W$ maps to an element with nonzero norm, hence to a nonzero element. This proves the claim, and \eqref{eq:pair} holds in $C\otimes_{k_{r_i}}C$.

\subsection{Extraction of a relation}

Choose a retained block $i$ and a nonzero row of some coefficient $U^{i,b_i}_\iota$, with index $\alpha$. Choose a $k_{r_i}$-linear map $\chi\colon C\to k_{r_i}$ that does not vanish on the entries of this row after taking $p^\iota$-th roots. Applying $\chi\otimes\mathrm{id}$ to \eqref{eq:pair} gives a nonzero row $c=(c_\nu)_{\nu\in I_i}$ with entries in $k_{r_i}$ such that $\sum_\nu c_\nu(\Upsilon_\kappa)_{\nu\beta}=0$ for all $\kappa$ and $\beta$. Extending $c$ by zero outside $I_i$, we obtain an element $c\in\calB$ with $c\Upsilon=0$. Since $\Upsilon=(I_n-G\calM)\mathrm{Fr}^a$ and $\mathrm{Fr}^a$ is invertible in $\calD$, this means $c=(cG)\calM$, so $c$ lies in the row space of $\calM$ over $\calD$. This proves Proposition~\ref{prop:rank-condition}. \qed

\subsection{Proof of Theorems~\ref{thm:carlitz} and~\ref{thm:main}}

If the inputs of every block are linearly independent over $k_{r_i}$, Theorem~\ref{thm:main} follows from Proposition~\ref{prop:criterion} and Proposition~\ref{prop:rank-condition}, as explained after Proposition~\ref{prop:rank-condition}. In general, choose in every block $I_i$ a subset $I_i'$ of $\rho_i$ indices such that the elements $x_\nu$ with $\nu\in I_i'$ form a basis of the $k_{r_i}$-span of the block. Every omitted input is a linear combination of the retained ones with coefficients in $k_{r_i}\subseteq C$, so the retained inputs still generate the maximal ideal of $S$ topologically, and $S$ is a quotient of the ring of formal power series in the retained variables by a prime ideal, of the same dimension. Applying the independent case to the retained inputs gives
\begin{equation*}
    \trdeg_C C\bigl(x_\nu,\ e_{r_i}^{[j]}(x_\nu)\ :\ \nu\in I_i',\ 0\leq j\leq N_i\bigr)\geq\dim S+\sum_i(N_i+1)\rho_i,
\end{equation*}
and adjoining the omitted inputs and their values can only increase the transcendence degree. This proves Theorem~\ref{thm:main}, and Theorem~\ref{thm:carlitz} is the case of a single block with $r_1=1$ and $N_1=0$. \qed

\section{Applications}\label{sec:consequences}

In this section we prove Corollary~\ref{cor:intersections} and Theorems~\ref{thm:closures} to~\ref{thm:inseparable}. We keep the notation of the introduction. In particular $M=\sum_i(N_i+1)|I_i|$, and $\mathbf E$ denotes the tuple of series $e_{r_i}^{[s]}(T_\nu)$ for $\nu\in I_i$ and $0\leq s\leq N_i$.

\subsection{Intersections with translated graphs}

We first record that the bound of Theorem~\ref{thm:main} is sharp.

\begin{lemma}\label{lem:sharp}
In the setting of Theorem~\ref{thm:main},
\begin{equation*}
    \trdeg_C C\bigl(x_\nu,\ e_{r_i}^{[s]}(x_\nu)\bigr)\leq\trdeg_C C(x_1,\ldots,x_n)+\sum_{i=1}^m(N_i+1)\rho_i.
\end{equation*}
\end{lemma}

\begin{proof}
Fix a block $I_i$, write $r=r_i$ and $N=N_i$, and choose a subset $I_i'\subseteq I_i$ such that the $x_\nu$ with $\nu\in I_i'$ form a basis of the $k_r$-span of the block. It suffices to show that $e_r^{[s]}(x_\mu)$ is algebraic over the field $F$ generated by all inputs and by the values $e_r^{[s']}(x_\nu)$ with $\nu\in I_i'$ and $s'\leq N$, for every $\mu\in I_i$ and $s\leq N$. Clearing denominators, we have $ax_\mu=\sum_{\nu\in I_i'}b_\nu x_\nu$ with $a,b_\nu\in A_r$ and $a\neq0$. Applying \eqref{eq:jet-action} to both sides, we find that modulo $w^{N+1}$ the series $Y=\sum_{s\leq N}e_r^{[s]}(x_\mu)w^s$ satisfies $\phi^{(r),w}_a(Y)\equiv\Theta$ for some $\Theta\in F[w]$. The coefficient of $w^0$ is $\phi^{(r)}_a(Y_0)=\Theta_0$, a nonzero polynomial equation for $Y_0$. For $s\geq1$, the terms of $\phi^{(r),w}_a(Y)$ of degree at least $q$ in $Y$ only involve the coefficients $Y_u$ with $uq\leq s$, so the coefficient of $w^s$ is $aY_s$ plus a polynomial in $Y_0,\ldots,Y_{s-1}$. By induction on $s$, every $Y_s$ is algebraic over $F$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:intersections}]
Let $\mathfrak p\subseteq C[[T_1,\ldots,T_n]]$ be the prime ideal of $U$, let $S=C[[T]]/\mathfrak p$ and let $t_\nu$ be the image of $T_\nu$, so that $\dim U=\dim S$. For each block, the rows $c\in k_{r_i}^{I_i}$ with $\sum_\nu c_\nu t_\nu=0$ form a $k_{r_i}$-subspace, and the common zero set of these rows is the smallest subspace $D_i\subseteq C^{I_i}$ defined over $k_{r_i}$ that contains the projection of $U$. Hence $\dim D_i=|I_i|-\dim\{c\}=\rho_i$, and Theorem~\ref{thm:main} gives
\begin{equation*}
    \trdeg_C C\bigl(a+t,\ b+\mathbf E(t)\bigr)=\trdeg_C C\bigl(t,\mathbf E(t)\bigr)\geq\dim U+\wt(D).
\end{equation*}
Every polynomial in the ideal of $V$ vanishes at $(a+t,b+\mathbf E(t))$, so these coordinates define a homomorphism from the coordinate ring of $V$ to the field of fractions of $S$, and the transcendence degree on the left is at most $\dim V$.

For the analytic statement, let $U$ be an irreducible rigid analytic subvariety of the intersection of $V$ with the graph of $\mathbf E$ over $\bbC_\infty$, and choose a smooth point $(a,b)$ of $U$. Since the graph projects isomorphically onto the inputs, and $\mathbf E(a+T)=\mathbf E(a)+\mathbf E(T)=b+\mathbf E(T)$ by additivity, the completion of $U$ at $(a,b)$ is an irreducible formal germ of $V\cap\Gamma_{a,b}$ of dimension $\dim U$. A polynomial that vanishes on this germ vanishes on $U$, by the identity principle on the irreducible rigid space $U$ \cite{conrad1999}, so the germ and $U$ have the same smallest rational direction. The analytic statement therefore follows from the formal one.
\end{proof}

\subsection{The groups \texorpdfstring{$H_D$}{H\_D}}

Let $D=\prod_iD_i$ be a rational direction, of dimension $d=\sum_id_i$ with $d_i=\dim D_i$. The formal graph over $D$ is the map $t\mapsto(t,\mathbf E(t))$ on the formal germ of $D$ at the origin, and $H_D$ is the Zariski closure of its image, that is, the zero set of the polynomials $f$ with $f(t,\mathbf E(t))=0$ for $t$ a generic point of the germ.

We first describe $H_D$ in adapted coordinates. Since $D_i$ is defined over $k_{r_i}$, the module $D_i\cap A_{r_i}^{I_i}$ is a saturated submodule of rank $d_i$ of the free module $A_{r_i}^{I_i}$ over the principal ideal domain $A_{r_i}$. Hence there is a matrix $U_i\in\mathrm{GL}_{I_i}(A_{r_i})$ that maps $D_i$ onto the coordinate subspace spanned by the first $d_i$ coordinates. Let $U$ be the block diagonal matrix with blocks $U_i$.

\begin{lemma}\label{lem:adapted}
There is a polynomial automorphism $\Psi_U$ of $\bbA^{n+M}_C$ of the form $(x,y)\mapsto(Ux,\Phi_U(x,y))$ such that $\Psi_U(t,\mathbf E(t))=(Ut,\mathbf E(Ut))$ as formal power series in independent variables $t$. If $N_1=\cdots=N_m=0$, then $\Phi_U(x,y)$ does not depend on $x$, and it is given by the matrix of polynomials $\phi^{(r_i)}_{(U_i)_{\mu\nu}}$.
\end{lemma}

\begin{proof}
For $\mu\in I_i$, we have $e_{r,w}\bigl(\sum_\nu(U_i)_{\mu\nu}t_\nu\bigr)=\sum_\nu e_{r,w}\bigl((U_i)_{\mu\nu}t_\nu\bigr)$ with $r=r_i$, and by \eqref{eq:jet-action} each term is, modulo $w^{N_i+1}$, a polynomial in $t_\nu$ and in the coefficients of $e_{r,w}(t_\nu)$. This defines $\Phi_U$, and the correction term in \eqref{eq:jet-action} vanishes modulo $w$, which gives the description for $N_i=0$. The polynomial map $\Psi_{U^{-1}}\circ\Psi_U$ is the identity on the formal graph over $C^n$. This graph is Zariski dense in $\bbA^{n+M}_C$, because by Theorem~\ref{thm:main}, applied to independent variables, its coordinates have transcendence degree $n+M$. Hence $\Psi_{U^{-1}}\circ\Psi_U$ is the identity, and similarly in the other order.
\end{proof}

\begin{proposition}\label{prop:HD}
Let $D'=\Psi_U(D)$ be the coordinate subspace above. Then $\Psi_U(H_D)=H_{D'}$, and $H_{D'}$ is the linear subspace of points $(x,y)$ with $x\in D'$ and $y_{\nu,s}=0$ whenever the coordinate $x_\nu$ vanishes on $D'$. In particular, $H_D$ is a connected algebraic subgroup of dimension $d+\wt(D)$. If all $N_i$ vanish, then $H_D=D\times H_D^{\mathrm{out}}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:adapted}, $\Psi_U$ maps the formal graph over $D$ onto the formal graph over $D'$, hence $H_D$ onto $H_{D'}$. On the formal graph over $D'$, the coordinates $x_\nu$ that vanish on $D'$ are zero, and so are their values $e_{r_i}^{[s]}(x_\nu)$. The remaining coordinates are the inputs $t_\nu$ of a free formal family of dimension $d$ and their values, and by Theorem~\ref{thm:main} they are algebraically independent, since there are $d+\wt(D')$ of them and $\wt(D')=\wt(D)$. Hence $H_{D'}$ is the linear subspace described in the statement. It follows that $H_D=\Psi_U^{-1}(H_{D'})$ is irreducible of dimension $d+\wt(D)$. It is a subgroup because the formal graph is additive: if $f$ vanishes on the graph, then $f(x+x')$ vanishes on the product of two copies of it, whose Zariski closure is $H_D\times H_D$. If all $N_i$ vanish, $\Psi_U$ acts separately on inputs and outputs by Lemma~\ref{lem:adapted}, and $H_{D'}=D'\times H_{D'}^{\mathrm{out}}$ gives $H_D=D\times H_D^{\mathrm{out}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:closures}]
The first assertion is Proposition~\ref{prop:HD}.

(a) Let $\widehat X_a$ be the formal germ of $X$ at the smooth point $a$, which is irreducible of dimension $\dim X$ and Zariski dense in $X$. Since $X-a\subseteq D$, the formal graph over $X$ at $(a,b)$ is contained in $Y_X=\{(x,y):x\in X,\ (x-a,y-b)\in H_D\}$. In the adapted coordinates of Proposition~\ref{prop:HD}, $Y_X$ corresponds to the product of $U(X-a)$ with a linear space of dimension $\wt(D)$, so $Y_X$ is irreducible of dimension $\dim X+\wt(D)$. On the other hand, a linear form over $k_{r_i}$ vanishes on $\widehat X_a-a$ if and only if it vanishes on $X-a$, so $D$ is also the smallest rational direction of the germ, and Theorem~\ref{thm:main} shows that the Zariski closure of the formal graph has dimension at least $\dim X+\wt(D)$. Hence it equals $Y_X$.

(b) Let $C=\bbC_\infty$ and $N_1=\cdots=N_m=0$. The graph of $\exp$ over $X$ is an irreducible rigid analytic variety isomorphic to $X$, and by the identity principle \cite{conrad1999} its Zariski closure equals that of its formal germ at $(a,\exp(a))$, which by (a) and Proposition~\ref{prop:HD} is $X\times(\exp(a)+H_D^{\mathrm{out}})$. Projecting to the outputs gives $\Zcl(\exp(X))=\exp(a)+H_D^{\mathrm{out}}$. By Lemma~\ref{lem:adapted} and \eqref{eq:action}, $\exp(D)=\Phi_{U^{-1}}(\exp(D'))$, and $\exp(D')$ is the coordinate subspace of the outputs belonging to the free coordinates, because each $e_r$ is surjective on $\bbC_\infty$ \cite{goss1996}. Hence $\exp(D)=H_D^{\mathrm{out}}$, and $\exp(a+D)=\exp(a)+H_D^{\mathrm{out}}$ by additivity. Finally, if $X$ is maximal among the irreducible algebraic subvarieties of $\exp^{-1}(Y)$, then $\exp(a+D)=\exp(a)+H_D^{\mathrm{out}}\subseteq\Zcl(\exp(X))\subseteq Y$, so $a+D\subseteq\exp^{-1}(Y)$, and $X=a+D$ by maximality.
\end{proof}

\begin{lemma}\label{lem:submodules}
Assume that $N_1=\cdots=N_m=0$. The connected algebraic subgroups of $C^n$ that are stable under the action of $A$ through $\phi^{(r_i)}$ on the coordinates of each block $I_i$ are exactly the groups $H_D^{\mathrm{out}}$ for rational directions $D$.
\end{lemma}

\begin{proof}
The group $H_D^{\mathrm{out}}$ is connected by Proposition~\ref{prop:HD}, and it is stable under the action of $A$ because $\phi^{(r_i)}_\theta(e_{r_i}(t))=e_{r_i}(\theta t)$ and $\theta D=D$. Conversely, let $H$ be such a subgroup, of dimension $b$. Since $C$ is perfect, $H$ is smooth. The formal inverse $\log$ of $\exp$ exists because $\exp$ has linear part the identity, and it satisfies $\log(\phi_\theta(y))=\theta\log(y)$. In logarithmic coordinates, the formal germ of $H$ at $0$ is a smooth formal germ $\Gamma$ of dimension $b$ that is stable under multiplication by $\theta$. Choose linear coordinates in which the tangent space $L$ of $\Gamma$ is a coordinate subspace, and write $\Gamma$ as a graph $v=R(u)$ over $L$, where $R$ has no constant or linear terms. Stability under $\theta$ gives $R(\theta u)=\theta R(u)$, so the homogeneous part $R_e$ of degree $e$ satisfies $(\theta^e-\theta)R_e=0$, and $R_e=0$ for $e\geq2$ because $\theta$ is not a root of unity. Hence $\Gamma$ is the formal germ of the linear space $L$, and $\exp$ maps the germ of $L$ into $H$. Let $D$ be the smallest rational direction containing $L$. Theorem~\ref{thm:main}, applied to a generic linear parametrization of $L$, shows that the formal graph over $L$ has Zariski closure of dimension at least $b+\dim D$. This closure is contained in $L\times H$, of dimension $2b$, so $\dim D\leq b=\dim L$ and $L=D$. Then $H$ and $H_D^{\mathrm{out}}$ are irreducible varieties of the same dimension containing the same formal germ at $0$, so they are equal.
\end{proof}

\subsection{Endomorphisms}

An endomorphism of $\phi^{(r)}$ over $C$ is an $\bbF_q$-linear polynomial $H\in C[X]$ with $H\circ\phi^{(r)}_\theta=\phi^{(r)}_\theta\circ H$, and a morphism from $\phi^{(r)}$ to $\phi^{(r')}$ is an $\bbF_q$-linear polynomial $H$ with $H\circ\phi^{(r)}_\theta=\phi^{(r')}_\theta\circ H$.

\begin{proof}[Proof of Theorem~\ref{thm:endomorphisms}]
(b) Comparing degrees in $H\circ\phi^{(r)}_\theta=\phi^{(r')}_\theta\circ H$ gives $q^r\deg H=q^{r'}\deg H$, so $H$ is constant if $r\neq r'$, and a constant $\bbF_q$-linear polynomial is zero.

(a) Let $H$ be an endomorphism with linear coefficient $c$. The series $z\mapsto H(e_r(z))$ is $\bbF_q$-linear and satisfies the functional equation of Lemma~\ref{lem:uniqueness}, so $H(e_r(z))=e_r(cz)$. Suppose that $c\notin k_r$. Applying Theorem~\ref{thm:main} to the single block consisting of $T$ and $cT$ in $C[[T]]$, which has dimension one and rank two over $k_r$, gives
\begin{equation*}
    \trdeg_C C\bigl(T,cT,e_r(T),e_r(cT)\bigr)\geq3,
\end{equation*}
whereas the left side is at most $2$ because $e_r(cT)=H(e_r(T))$. Hence $c\in k_r$, and we write $c=b/a$ with coprime $a,b\in A_r$ and $a$ monic. Substituting $aT$ for $T$ in $H(e_r(T))=e_r(cT)$ and using \eqref{eq:action} gives $H(\phi^{(r)}_a(e_r(T)))=\phi^{(r)}_b(e_r(T))$, and since the nonconstant series $e_r(T)$ is transcendental over $C$, we obtain $H\circ\phi^{(r)}_a=\phi^{(r)}_b$. If $a$ is not constant, the polynomial $\phi^{(r)}_a$ has a nonzero root $\omega$, because it is separable of degree $q^{r\deg a}>1$. Then $\phi^{(r)}_b(\omega)=0$, and choosing $x,y\in A_r$ with $xa+yb=1$ gives $\omega=\phi^{(r)}_x(\phi^{(r)}_a(\omega))+\phi^{(r)}_y(\phi^{(r)}_b(\omega))=0$, a contradiction. Hence $a=1$ and $c\in A_r$. Finally, $H-\phi^{(r)}_c$ is an endomorphism with linear coefficient zero, so $(H-\phi^{(r)}_c)(e_r(z))=e_r(0)=0$, and $H=\phi^{(r)}_c$. Uniqueness holds because the linear coefficient of $\phi^{(r)}_a$ is $a$.
\end{proof}

\subsection{Inseparable restriction}

\begin{proof}[Proof of Theorem~\ref{thm:inseparable}]
The module $\psi^{(\nu)}$ is obtained by letting $\theta=P(t_\nu^{a_\nu})$ act through the polynomial in $t_\nu$, so $\psi^{(\nu)}_\theta$ has constant term $P(t)=\theta$ and degree $q^{r_\nu a_\nu\deg P}$, which shows that $\psi^{(\nu)}$ is a Drinfeld $A$-module of rank $r_\nu a_\nu\deg P$. Its exponential is the exponential of $t_\nu X+X^{q^{r_\nu}}$, namely $F_\nu(z)=\sum_hz^{q^{r_\nu h}}/D_{r_\nu,h}(t_\nu)$, by Lemma~\ref{lem:uniqueness} applied over $\bbF_q[t_\nu]$. Since $D_{r,h}\in\bbF_p[\theta]$ and $a_\nu$ is a power of $p$, we have $D_{r_\nu,h}(t_\nu)^{a_\nu}=D_{r_\nu,h}(t)$, and therefore $F_\nu(X)^{a_\nu}=e_{r_\nu,t}(X^{a_\nu})$.

Let $\mathfrak q$ be the kernel of the homomorphism $C[[Y_1,\ldots,Y_n]]\to S$ given by $Y_\nu\mapsto x_\nu^{a_\nu}$, and let $S'=C[[Y]]/\mathfrak q$. The ring $S$ is finite over $S'$, generated by the monomials $x^\beta$ with $0\leq\beta_\nu<a_\nu$, so $\dim S'=\dim S$. Each $x_\nu$ is algebraic over $C(x_\nu^{a_\nu})$, and each $F_\nu(x_\nu)$ is algebraic over $C(F_\nu(x_\nu)^{a_\nu})$, so
\begin{equation*}
    \trdeg_C C\bigl(x_\nu,F_\nu(x_\nu)\bigr)=\trdeg_C C\bigl(x_\nu^{a_\nu},e_{r_\nu,t}(x_\nu^{a_\nu})\bigr).
\end{equation*}
The right side is bounded below by Theorem~\ref{thm:main}, applied to $S'$ with the embedding of $\bbF_q(\theta)$ into $C$ that sends $\theta$ to $t$, with blocks given by the values of $r_\nu$ and with $N_i=0$. This gives the asserted bound.
\end{proof}

\subsection{Examples}

\begin{example}\label{ex:one-variable}
For finitely many pairs $(r,s)$ with $r\geq1$ and $s\geq0$, the series $e_r^{[s]}(T)$ are algebraically independent over $C(T)$. Indeed, let $r_1,\ldots,r_m$ be the distinct ranks that occur, and let $N_i$ be the largest $s$ occurring with $r_i$. Take one block for each rank, each consisting of a single input, and let $\mathfrak p$ be the kernel of the map $C[[X_1,\ldots,X_m]]\to C[[T]]$ sending every $X_i$ to $T$, so that $S\cong C[[T]]$ and $\rho_i=1$. Theorem~\ref{thm:main} gives transcendence degree at least $1+\sum_i(N_i+1)$ for the field generated by $T$ and the series $e_{r_i}^{[s]}(T)$ with $s\leq N_i$, which is the number of these generators.
\end{example}

\begin{example}\label{ex:frobenius-inputs}
The series $T,e_C(T),e_C(T^p),\ldots,e_C(T^{p^a})$ are algebraically independent over $C$, although the inputs $T,T^p,\ldots,T^{p^a}$ are algebraically dependent. Indeed, these inputs are linearly independent over $k$, and they generate a formal family of dimension one, so Theorem~\ref{thm:carlitz} gives transcendence degree at least $(a+1)+1$.
\end{example}

\begin{example}\label{ex:constants}
Let $\zeta\in\bbF_{q^r}$. In a block of rank $r$, the inputs $T$ and $\zeta T$ span a space of dimension one over $k_r$, in accordance with $e_r(\zeta T)=\zeta e_r(T)$. If $\zeta\notin\bbF_{q^{r'}}$, then in a block of rank $r'$ they span a space of dimension two, and Theorem~\ref{thm:main} shows that $e_{r'}(T)$ and $e_{r'}(\zeta T)$ are algebraically independent over $C(T)$.
\end{example}

\begin{remark}\label{rem:rank-one}
Every Drinfeld $A$-module of rank one over $C$ is of the form $\psi_\theta=\theta X+cX^q$ with $c\neq0$. If $u\in C$ satisfies $u^{q-1}=c$, then $e_\psi(z)=u^{-1}e_C(uz)$ satisfies $e_\psi(\theta z)=\theta e_\psi(z)+c\,e_\psi(z)^q$, so it is the exponential of $\psi$ by Lemma~\ref{lem:uniqueness}. Applying Theorem~\ref{thm:carlitz} to the inputs $ux_1,\ldots,ux_n$ shows that the bound of Theorem~\ref{thm:carlitz} holds for $e_\psi$.
\end{remark}

\section{Further directions}\label{sec:further}

The methods of this paper raise several further questions.

\paragraph{Uniformity and unlikely intersections.} In characteristic zero, Ax-Schanuel theorems are combined with uniformity statements, which bound the exceptional subgroups in algebraic families of varieties, to study unlikely intersections. Corollary~\ref{cor:intersections} admits such a uniform version, and it would be interesting to combine it with height bounds in the direction of the conjecture of Brownawell and Masser for powers of the Carlitz module \cite{brownawellmasser2022}, and with the counting methods of Binyamini, Novikov and Saettone \cite{bns2026pilazannier,binyaminikato2025}.

\paragraph{Other Drinfeld modules.} The modules $\phi^{(r)}$ have complex multiplication by the constant field extensions $k_r$, and their exponentials have explicit coefficients. The arithmetic part of our proof uses these coefficients through the poles of $1/D_{r,h}$ at primes of large degree. It is natural to ask for an Ax-Schanuel theorem for the exponential of an arbitrary Drinfeld module, for instance a Drinfeld module of rank two without complex multiplication, where independence should be measured over the field of fractions of its endomorphism ring.

\paragraph{Special values.} Theorem~\ref{thm:main} is a functional analogue of the Denis-Schanuel conjecture with coefficient derivatives \cite{denis1995}, \cite[Conjecture~2.2]{pellarin2017}. In characteristic zero, Ax's theorem implies that Schanuel's conjecture holds for the numbers in a countable subfield of $\bbC$ closed under the relevant operations. It would be interesting to find a similar consequence of Theorem~\ref{thm:main} for special values of the Carlitz exponential.

\section{Formal verification}\label{sec:formal}

The main theorems of this paper, Theorems~\ref{thm:carlitz} and~\ref{thm:main}, have been fully formalized in the Lean~4 proof assistant \cite{demoura2021lean4}, using the Mathlib library \cite{mathlib2020}. The Lean source is available on \href{https://github.com/atodorov284/carlitz-ax-schanuel}{GitHub} and archived on Zenodo \cite{carlitzaxschanuel}. It is written for Lean version 4.36.0 and Mathlib commit \texttt{fc4f59e}, and it uses the Tau Ceti library for the geometry of curves over finite fields. The proofs of the main theorems contain no unproved statements and depend only on the three standard axioms of Lean, namely propositional extensionality, the axiom of choice and the soundness of quotients. The formalizations of Theorems~\ref{thm:carlitz} and~\ref{thm:main} have been independently verified and registered in the Palomar registry of machine-checked Lean formalizations as entry \texttt{PALOMAR-2026-12-20-000106}, version~2 \cite{palomar2026carlitzaxschanuel}. The formalization of the applications in Section~\ref{sec:consequences} is in progress, and the corresponding results will be registered as it is completed. The use of AI tools in this work is described in the Declarations at the end of the paper.

\subsection{The formal statements}

In the formalization, $\bbF_q$ is an arbitrary finite field, $k$ is the field of rational functions over it, and $C$ is an arbitrary algebraically closed field equipped with a ring homomorphism from $k$. The formal family is the quotient of the ring of multivariate formal power series over $C$ by a prime ideal, exactly as in the introduction. The Carlitz factorials, the series $e_r$ and their coefficient hyperderivatives are defined by their coefficients, the hyperderivatives through the substitution $\theta\mapsto\theta+w$ of Section~\ref{sec:prelim}, and the field $k_r$ inside the field of fractions of the formal family is defined as the subfield generated by $k$ and the roots of $y^{q^r}=y$. The theorems are stated in the following equivalent form: for every integer $h$ at most the Krull dimension of the formal family, there is a subset of the coordinates of the required size that is algebraically independent over $C$. Taking $h=\dim S$ gives the transcendence degree bounds of the introduction. The blocks of Theorem~\ref{thm:main} are encoded as consecutive groups of variables, which is no loss of generality.

The prime count of Proposition~\ref{prop:chebotarev} is proved in the formalization, so the theorems are unconditional. The proof reduces it to counting points on curves over finite fields, using the rationality of their zeta functions and an estimate for the zeros.

\subsection{Checking the statements}

A formal proof is only as reliable as the formal statement it proves. To make the statements easy to check, the repository contains a file \texttt{Challenge.lean} that states the main theorems using only Mathlib, together with every definition they use, while their proofs are omitted. The tool \texttt{lake comparator} checks that the formal development proves exactly these statements, with the same definitions. A reader who wishes to verify that the formal theorems are the theorems of this paper therefore only needs to read \texttt{Challenge.lean}.

\subsection{Correspondence with the paper}

The formal proofs follow the arguments of Sections~\ref{sec:prelim} to~\ref{sec:proof}. Table~\ref{tab:lean} lists the formal statements corresponding to the main results.

\begin{table}[!ht]
    \caption{Formal statements of the main results. All names are in the namespace \texttt{CarlitzAxSchanuel}.}\label{tab:lean}
    \begin{tabular}{@{}ll@{}}
        \toprule
        Result & Lean declaration\\
        \midrule
        Theorem~\ref{thm:carlitz} & \texttt{carlitz\_ax\_schanuel}\\
        Theorem~\ref{thm:main} & \texttt{carlitz\_ax\_schanuel\_mixed}\\
        Theorem~\ref{thm:main}, independent blocks & \texttt{carlitz\_ax\_schanuel\_mixed\_of\_linearIndependent}\\
        Proposition~\ref{prop:chebotarev} & \texttt{Chebotarev.frobeniusCountCofinalAll}\\
        \bottomrule
    \end{tabular}
\end{table}
\FloatBarrier

\section*{Declarations}
\enlargethispage{\baselineskip}
Generative AI tools were used throughout the development of this work. The initial proof idea was obtained together with ChatGPT (Astra 6.3), and the mathematical arguments and abstractions were subsequently developed by the author with its assistance. The formalization in Lean~4 was carried out predominantly by AI agents using Claude Opus 5.5, OpenAI Codex (Sol and Luna), DeepSeek V4 Flash and Gemini Helium.

The mathematical arguments and the correspondence between the statements in the manuscript in natural language and their formal Lean counterparts were assessed on multiple occasions using Claude Opus 5.5 and GPT-6.2 Sol. The formal proofs were checked by the Lean kernel and the formalizations of Theorems~\ref{thm:carlitz} and~\ref{thm:main} were subsequently verified and registered in the Palomar registry.

The manuscript was prepared by the author with the assistance of GPT-6.2 Sol and Claude Opus 5.5.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}